\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.1in,textheight=9in,centering,
  headheight=14pt,headsep=16pt]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={The Incompatibility of Infinite-Exponent Partition Relations with Well-Ordered Choice},
 pdfauthor={Mitchell Spector},
 pdfsubject={Well-ordered choice, infinite-exponent partition relations and symmetric extensions}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\WOC}{\mathsf{WOC}}
\newcommand{\SVC}{\mathsf{SVC}}
\newcommand{\OD}{\mathrm{OD}}
\newcommand{\HOD}{\mathrm{HOD}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\B}{\omega^\omega}
\newcommand{\Pow}{\mathcal P}
\newcommand{\A}{\mathcal A}
\newcommand{\ot}{\operatorname{otp}}
\newcommand{\pair}[1]{\langle #1\rangle}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}

\newcommand{\Fn}{\operatorname{Fn}}
\newcommand{\RO}{\operatorname{RO}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\reg}{\operatorname{reg}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tc}{\operatorname{tc}}
\newcommand{\nr}{\operatorname{nrk}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\G}{\mathcal G}
\newcommand{\X}{\mathcal X}
\newcommand{\Sys}{\mathfrak S}
\newcommand{\one}{\mathbf 1}
\newcommand{\val}[1]{\lVert #1\rVert}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}

\begin{document}

\title[Infinite-Exponent Partition Relations and Well-Ordered Choice]{The Incompatibility of Infinite-Exponent\\
Partition Relations with Well-Ordered Choice}
\author{Mitchell Spector}
\date{December 27, 2026}

\begin{abstract}
Let $\WOC$ (\emph{well-ordered choice}) denote choice for
well-ordered families. We prove in $\ZF+\WOC$ that
$\omega\nrightarrow(\omega)^\omega$, which means that the infinite
subsets of $\omega$ admit a two-coloring with no infinite
homogeneous set. By a theorem of Kleinberg and Seiferas, $\WOC$
thus rules out all nontrivial two-color partition relations of
infinite exponent on ordinals.

We also show that the two-color conclusion can be strengthened to
$\lambda\nrightarrow[\beta]^\alpha_\omega$ for all infinite ordinals
$\alpha\leq\beta\leq\lambda$.
In fact, for each $\lambda$ we give a single coloring of all infinite
subsets of $\lambda$, with the natural numbers as colors, such that
for every infinite ordinal $\alpha$ and every $H\subseteq\lambda$
of order type at least $\alpha$, every color occurs on some subset
of $H$ of order type $\alpha$. Moreover, starting with any infinite
subset and successively deleting its least member, we see every
finite sequence of colors infinitely often.

If we require the color to change at every such deletion, three
colors suffice. Two need not suffice, even for the infinite
subsets of $\omega$. With three colors we can arrange that every
finite sequence of colors permitted by this requirement occurs
infinitely often, whatever the starting set.

We give three proofs that $\WOC$ yields a well-orderable family
in $\omega^\omega$ unbounded under eventual domination.
From such a family we obtain both colorings, using $\WOC$ again
to choose cofinal sequences. All three proofs use a covering
construction for $X=V_{\omega_1+\omega_1+1}$. Under dependent
choices, every well-orderable $W\subseteq X$ is contained in a
set $C\subseteq X$ such that $C$ and a well-order of $C$ are
definable from ordinals and a single $q\in X$.

The first and third proofs use a strengthening of Hjorth's
theorem on infinite tails, while the second proof is combinatorial.
In the first, we show that for some $q\in X$ the functions in
$\omega^\omega$ definable from $q$ and ordinals form an unbounded
family. The second proof uses trees on $\omega$ and a decreasing
transfinite sequence of sets. The third proof uses the further
fact that every inner model containing $X$ computes the same
ordered cover from the same parameters. This absoluteness lets us
transfer $\WOC$ from $V$ to the least inner model containing
$\HOD$ and $X$, where we obtain the unbounded family.

We also prove a uniformity result in $\ZF$. For each ordinal $\eta>0$,
the models obtained by adjoining a single $a\in V_\eta$ to $\HOD$
are all symmetric extensions of $\HOD$ by one common symmetric system.
The forcing notion, group of automorphisms and normal filter of
subgroups are fixed in $\HOD$. The witnessing generic filters may vary
with $a$ and can all be taken in one set-forcing extension of $V$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Can one color the infinite subsets of $\omega$ red and blue so that
every infinite set has infinite subsets of both colors?

For a set $A$ of ordinals, let $[A]^\alpha$ be the set of subsets
of $A$ of order type $\alpha$. Parentheses indicate two colors.
We write $\lambda\to(\beta)^\alpha$ if
for every coloring
$c:[\lambda]^\alpha\to 2$ there is some $H\in[\lambda]^\beta$
such that $c$ is constant on $[H]^\alpha$. Such a set $H$ is
\emph{homogeneous} for $c$. The negation is written
$\lambda\nrightarrow(\beta)^\alpha$. We call an infinite-exponent
partition relation \emph{nontrivial} if
$\omega\leq\alpha\leq\beta\leq\lambda$. We write
$\lambda\nrightarrow[\beta]^\alpha_\omega$ if there is a coloring
of $[\lambda]^\alpha$ by natural numbers which takes every value
in $\omega$ on $[H]^\alpha$ for every $H\in[\lambda]^\beta$.

Our question, then, is whether $\omega\nrightarrow(\omega)^\omega$.
The axiom of choice gives such a coloring.

Mathias \cite[Theorem~5.0 and proof of
Metatheorem~5.1, p.~87]{Mathias} showed that
$\omega\to(\omega)^\omega$ holds in Solovay's model \cite{Solovay}.
Thus, relative to a strongly inaccessible cardinal,
$\omega\to(\omega)^\omega$ is consistent with the axiom of
dependent choices ($\DC$).

Kleinberg and Seiferas \cite[\S3, pp.~300--301]{KS} considered the
intermediate assumption of \emph{well-ordered choice} ($\WOC$).
This is the assertion that for each ordinal $\eta$, every family
$\pair{A_\xi:\xi<\eta}$ of nonempty sets has a choice function.
Over $\ZF$, $\WOC$ is strictly stronger than $\DC$ and strictly
weaker than the full axiom of choice
\cite[Theorems~8.2, 8.3 and 8.9]{Jech}. In Section~\ref{sec:cover}
we recall Jensen's proof that $\WOC$ implies $\DC$.

Kleinberg and Seiferas showed that under $\WOC$ any nontrivial
two-color partition
relation of infinite exponent implies $\omega\to(\omega)^\omega$.
They take the source to be a cardinal. For an arbitrary ordinal
$\lambda$, take a cardinal $\kappa>\lambda$ by Hartogs' theorem.
Restricting colorings to $[\lambda]^\alpha$ shows that
$\lambda\to(\beta)^\alpha$ implies $\kappa\to(\beta)^\alpha$.

Kleinberg and Seiferas left open whether $\omega\to(\omega)^\omega$
is compatible with $\WOC$. The question was explicitly noted
in \cite[p.~34]{Spector}.
In 2009 and again in 2022, Caicedo \cite{Caicedo09,Caicedo22}
reported that, to his knowledge, it was still open.

We work in $\ZF$ and indicate additional choice assumptions when
they are used. For $f,g\in\B$ let $f\leq^*g$ mean that
$f(n)\leq g(n)$ for all sufficiently large $n$. A family
$\mathcal F\subseteq\B$ is \emph{unbounded} if no single $g\in\B$
satisfies $f\leq^*g$ for every $f\in\mathcal F$.

% Give the introduction's second page enough room for the two main
% theorems with their natural spacing, including on newer TeX systems.
\enlargethispage{2\baselineskip}

\begin{main}\label{main:unbounded}
Well-ordered choice implies the existence of a well-orderable
unbounded subset of $\B$.
\end{main}

One cannot in general obtain a well-orderable \emph{dominating}
family, that is, a family $\mathcal F\subseteq\B$ such that every
$g\in\B$ satisfies $g\leq^* f$ for some $f\in\mathcal F$.
In Truss's model $N_{\aleph_1}$ \cite{Truss}, $\WOC$ holds, but no
well-orderable family is dominating (see Chen
\cite[Theorem~3.5 and Corollary~4.1]{Chen}). For a direct proof, use Chen's
presentation \cite[\S3, Theorem~3.1(1)--(2)]{Chen}.
Over $L$ force with the finite partial functions from
$\omega_1\times\omega$ to $\omega$, ordered by extension, and
let $c_\xi\in\B$ be the Cohen function at coordinate $\xi$.
The inner model $N_{\aleph_1}$ contains every proper initial
segment of the sequence. If $\mathcal F\subseteq\B$ is
well-orderable there, then for some $\alpha<\omega_1$,
\[
          \mathcal F\subseteq L[\pair{c_\xi:\xi<\alpha}].
\]
For each $f\in\mathcal F$ and $k<\omega$, it is dense over this
initial extension to require $c_\alpha(n)>f(n)$ at some fresh
$n\geq k$. Thus $c_\alpha\in N_{\aleph_1}$ escapes eventual
domination by every member of $\mathcal F$.

For an infinite set $a$ of ordinals put $Sa=a\setminus\{\min a\}$.
Its \emph{forward orbit} consists of the successive tails $S^ja$,
$j<\omega$, beginning with $a$ itself.

\begin{main}\label{main:partition}
Assume $\WOC$. For all infinite ordinals $\alpha\leq\beta\leq\lambda$,
\[
       \lambda\nrightarrow(\beta)^\alpha
       \qquad\text{and}\qquad
       \lambda\nrightarrow[\beta]^\alpha_\omega .
\]
In fact, for each infinite ordinal $\lambda$ there is a single
coloring $c$ of all infinite subsets of $\lambda$ by natural
numbers such that for every infinite $a\subseteq\lambda$ and every
nonempty finite sequence $s$ of natural numbers there are infinitely
many $j<\omega$ for which
\[
                c(S^{j+i}a)=s(i)\qquad(i<|s|).
\]
The color of $a$ depends only on its first $\omega$ members.
\end{main}

In particular, by taking parity we get a two-coloring for which
the color of any infinite set can be changed by deleting a finite
\emph{initial segment}.

\step{Changes from the first version}
The original Theorem~\ref{main:partition} gave a two-coloring for
each infinite order type, with a change of color after a suitable
finite deletion.
Now one coloring works for all infinite order types in $\lambda$,
realizing every finite word infinitely often on successive tails.
Section~\ref{sec:color} gives a separate coloring for proper words
and shows that under $\WOC$ three colors suffice for a proper
coloring of the shift graph while two need not. We also give
another proof of the upper bound in Lupini's answer to Shani's
Question~5.3.

\newpage
\section{Outline of the proofs}\label{sec:outline}

The key to the partition theorem (Theorem~\ref{main:partition}) is
Theorem~\ref{main:unbounded}, which gives a well-orderable unbounded
family in $\B$ under $\WOC$. We give three proofs of
Theorem~\ref{main:unbounded}. For a complete proof of both theorems,
begin with Section~\ref{sec:color} and stop just before
Corollary~\ref{cor:generic} in Section~\ref{sec:cover}.

\begingroup
\renewcommand{\step}[1]{\par\vspace{4pt}\noindent\textbf{\textit{#1.}}\enspace\ignorespaces}
\step{The coloring (Theorem~\ref{main:partition}, given Theorem~\ref{main:unbounded})}
The unbounded family gives a well-ordered list of partitions of
$\omega$ into finite intervals. For infinite $a\subseteq\omega$
take the first partition for which the numbers of points of $a$
in the intervals are unbounded. Deleting the least point preserves
this choice. In an interval containing $r+1$ points, the number
left after the current point counts down from $r$ to zero.
We use these numbers to index a sequence containing every finite
word. Reading a reversal backwards gives the word itself.
For larger ordinals we use cofinal sequences to form the intervals.

A second use of the countdown gives a proper three-coloring.
Di Prisco's partition result rules out two colors in Truss's
model. In Shani's model we use the ground-model functions to
obtain Lupini's upper bound together with recurrence.

\step{The covering lemma (common to all three proofs of Theorem~\ref{main:unbounded})}
Put $X=V_{\omega_1+\omega_1+1}$.
Given a well-orderable $W\subseteq X\times\B$, we construct in
Section~\ref{sec:cover} a set $C\supseteq W$ and a well-order of $C$,
both definable from ordinals and a single $q\in X$. Thus each member of $W$ is
definable from $q$ and its ordinal position in $C$. We need no
definition of $W$ itself.

For $i<\omega_1$ order the approximations $(x\cap V_{\omega_1+i},d)$
to pairs $(x,d)\in W$ by first occurrence in a fixed well-order of $W$.
Distinct pairs eventually occupy distinct positions. Applying
Galvin--Hajnal ranks to the functions recording these positions,
we distinguish the pairs by an ordinal and a subset of $\Pow(\omega_1)$.
The code $q$ records the orders of the approximations and a well-order
of just those subsets that occur.

\step{The first proof of Theorem~\ref{main:unbounded}}
If we use each successive bound as a new parameter, each bound
dominates the functions definable from \emph{earlier} bounds and
ordinals. To apply Hjorth's theorem we need domination over the
entire \emph{later} tail.

Write $\OD_q$ for the class of sets definable from $q$ and ordinals.
Call $q\in X$ \emph{good} if $\OD_q$ meets every nonempty ordinal
definable subset of $X\times\B$. These subsets form a well-orderable
family. Use $\WOC$ to choose a pair from each and apply the covering
lemma to the range of the choice function. The resulting $q$ is good.

Suppose $d$ bounds $\B\cap\OD_u$ for some good $u$. The set of
all such pairs $(u,d)$ is itself nonempty and ordinal definable.
Starting with $q_0=q$, let $(q_{n+1},d_n)$ be the pair in this
set with least definition code relative to $q_n$.
Since $q_n$ is good, the pair exists and $q_{n+1}$ is good.
Restarting at $q_{n+1}$ recovers the \emph{entire} tail
$\pair{d_{n+1},d_{n+2},\ldots}$. Thus $d_n$ eventually dominates
every function in $\B$ constructible from that tail, contrary to
Hjorth's theorem (Section~\ref{sec:tail}). Hence $\B\cap\OD_q$,
well-orderable by definition codes, is unbounded.

\step{The second proof of Theorem~\ref{main:unbounded}}
The combinatorial argument at the end of Section~\ref{sec:cover}
does not use Section~\ref{sec:tail}. Starting with $X\times\B$,
we successively thin the set of pairs, taking intersections at limits.
From the current set $S$ we keep just those $(u,d)$ for which the
cover coded by $u$ meets $S$ and $d$ eventually dominates a certain
function $f_S(u)$. Using trees on $\omega$, we define $f_S$ so that
every nonempty $S$ shrinks. Eventually we reach the empty set.
By $\WOC$ choose a pair at each nonempty stage and let $q$ code a
cover of the chosen pairs. A common bound $d$ for the functions
$f_S(q)$ at these stages would make $(q,d)$ survive every stage.

\step{The third proof of Theorem~\ref{main:unbounded} (using Theorem~\ref{main:transfer})}
By absoluteness of the ordered cover, $\WOC$ passes
to the least inner model containing $\HOD$ and $X$
(Section~\ref{sec:transfer}). There Blass's axiom of small violations
of choice lets us code the entire sequence of chosen pairs. The first
argument yields a family unbounded even in $V$, since the model
contains every real.

\step{The symmetric extension (Theorem~\ref{main:uniform})}
Section~\ref{sec:uniform} gives a uniform construction in $\ZF$ of this
model as a symmetric extension of $\HOD$. None of the three proofs uses this result.
\endgroup

\newpage
\begingroup
\linespread{0.94}\selectfont
\section{From an unbounded family to a coloring}\label{sec:color}

As Zhang \cite{Zhang} observes, $\omega\to(\omega)^\omega$
implies that every well-orderable family in $\B$ is bounded.
For $\B\cap L[r]$, $r$ a real, Judah and Shelah
\cite[Corollary~2.4]{JS} obtain boundedness from the Ramsey
property for $\boldsymbol{\Delta}^1_2$ sets.
The first version of this paper combined the pair coloring of
Blass \cite[proof of Theorem~16]{BlassPar}
with the method of taking the first pair coloring for which no
tail is homogeneous, as in Judah and Shelah
\cite[proof of Lemma~2.2, pp.~218--219]{JS}. In (2) of that proof
a finite deletion changes the color.

Kleinberg and Seiferas \cite[Lemma~4.1, pp.~303--304]{KS} record
which intervals are met. We count the points in each.
At $\omega$ the partitions with unbounded intersection sizes already
occur in Hru\v s\'ak, Mart\'inez-Ranero, Ramos-Garc\'ia and
T\'ellez-Nieto \cite[published version, Definition~2 and proof of
Theorem~1, pp.~407--408]{HMRT}. Compare Blass
\cite[proof of Proposition~19(a)]{BlassPar} and the use of interval
counts for a fixed partition in Di Prisco and Todorcevic \cite[\S5, p.~42]{DPT15}.

\begin{lemma}\label{lem:color}
Let $\lambda$ be an infinite ordinal. Suppose there is a
well-orderable unbounded family in $\B$ and we are given, for
each $\zeta\leq\lambda$ of cofinality $\omega$, a strictly increasing
sequence $\pair{b^\zeta_i:i<\omega}$ cofinal in $\zeta$, with
$b^\zeta_0=0$. There is a function $d$ from the infinite subsets
of $\lambda$ to $\omega$, depending only on the first $\omega$
members of its argument, such that
\[
               d(Sa)=d(a)-1\qquad\text{if }d(a)>0 .
\]
For each $r<\omega$ the values of $d$ count down from $r$ to $0$
infinitely often on every forward orbit.

In particular, for $\lambda=\omega$ a well-orderable unbounded
family alone suffices in $\ZF$ to give a two-coloring of
$[\omega]^\omega$ with no infinite homogeneous set.
\end{lemma}

\begin{proof}
Enumerate the family as $\pair{h_\xi:\xi<\eta}$. Put $f_\xi(0)=0$
and $f_\xi(n)=n+\max_{i\leq n}h_\xi(i)$ for $n>0$. Each $f_\xi$
is strictly increasing, and the family is still unbounded since
$h_\xi\leq^* f_\xi$.

For infinite $a\subseteq\lambda$ write $a(0),a(1),\ldots$ for its
first $\omega$ members in increasing order. Put
$\zeta=\sup_{n<\omega}a(n)$. Then $\zeta$ has cofinality $\omega$
and may equal $\lambda$. The first $\omega$ members of $a$ are
exactly the members of $a\cap\zeta$. For each $\xi<\eta$ partition
$\zeta$ into the intervals
\[
             I^\xi_j=[b^\zeta_{f_\xi(j)},b^\zeta_{f_\xi(j+1)})
                        \qquad(j<\omega).
\]
Only finitely many members of $a$ lie below the right endpoint of
any one of these intervals.

For some $\xi$ the numbers $|a\cap I^\xi_j|$ are unbounded as $j$
varies. Otherwise put
\[
              g(n)=\min\{i<\omega:a(n^2)<b^\zeta_i\}.
\]
Fix $\xi$ and let $M$ bound the sizes of these intersections for
this $\xi$. The first $n$ intervals together contain at most $Mn$
points of $a$. Thus for $n>M$ we have $Mn<n^2$ and
\[
             b^\zeta_{f_\xi(n)}\leq a(n^2)<b^\zeta_{g(n)} .
\]
Hence $f_\xi\leq^*g$. The same $g$ works for every $\xi$, a
contradiction.

Take the least $\xi$ giving unbounded counts. Deleting the
least point of $a$ leaves $\zeta$ unchanged and alters just one
count for each partition.
Thus the same $\xi$ is selected for $Sa$. Let $I$ be the first
interval of this partition meeting $a$, and put
\[
                         d(a)=|a\cap I|-1 .
\]
If $d(a)>0$, the interval $I$ still meets $Sa$, so
$d(Sa)=d(a)-1$. Only finitely many members of $a$
precede each occupied interval. One containing $m$ points thus
gives the successive values $m-1,\ldots,0$. For each $r$ infinitely
many intervals contain at least $r+1$ points, since the counts are
finite and unbounded.

When $\lambda=\omega$ take $b^\omega_i=i$. Both $1$ and $0$ occur
on every orbit, so the parity of $d$ gives the required two-coloring.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:partition} from Theorem~\ref{main:unbounded}]
Fix $\lambda\geq\omega$. Theorem~\ref{main:unbounded} supplies the
unbounded family. The ordinals $\zeta\leq\lambda$ of cofinality
$\omega$ form a well-ordered set, so $\WOC$ supplies the sequences
in Lemma~\ref{lem:color}.

Fix $u\in\B$ containing every nonempty finite word of natural
numbers as a consecutive block, by concatenating the words in
order of their natural number codes. Put $c(a)=u(d(a))$. If the
reversal of $s$ begins at position $p$ in $u$, then as $d$ counts
down from $p+|s|-1$ to $p$, the colors spell $s$. This happens
infinitely often on every forward orbit.

For $H\in[\lambda]^\beta$ take its initial segment $a$ of order
type $\alpha$. Each $S^ja$ still has order type $\alpha$, since
the first $\omega$ points retain order type $\omega$ after a finite
initial deletion and the rest of $a$ is unchanged. Applying the
result to words of length one, we see that $c$ takes every value
on $[H]^\alpha$. Its parity takes both values even on the tails
of $a$.
\end{proof}

The \emph{shift graph} on the infinite subsets of $\lambda$ has
edges $\{a,Sa\}$. A proper coloring gives different colors to
adjacent vertices. We call a word \emph{proper} if adjacent
letters are unequal. Since the coloring of
Theorem~\ref{main:partition} realizes repeated letters, the
following result requires a separate coloring.

\begin{cor}\label{cor:proper}
Assume $\WOC$. For each infinite ordinal $\lambda$ and each
$3\leq k\leq\omega$ there is a proper $k$-coloring of the shift
graph on all infinite subsets of $\lambda$ for which every
nonempty finite proper word over $k$ occurs infinitely often on
every forward orbit.
\end{cor}

\begin{proof}
Use $d$ as above. Form a sequence $v(1),v(2),\ldots$ in $k$ with
$v(1)=2$ and unequal adjacent terms. After the initial $2$ append
all nonempty finite proper words in order of their codes. Whenever
the last letter already written equals the first letter to be
appended, insert the least different letter between them.

For $d(a)>0$ set $c_k(a)=v(d(a))$. If $d(a)=0$, let $h$ be
least with $d(S^ha)>0$. Such an $h$ exists by Lemma~\ref{lem:color}.
Starting with the color of $S^ha$, work backwards to $a$, at each
step using the least of $0,1$ different from the color of the
successor. This finite rule agrees on common tails, since at each
intervening zero the first positive value ahead is the same one.

If $d(a)\geq2$, then $c_k(a)$ and $c_k(Sa)$ are consecutive
terms of $v$.
If $d(a)=1$, the color of $a$ is $2$ and that of $Sa$ is $0$ or
$1$. At a zero the rule itself gives different colors.
The reversal of any proper word occurs in $v$, so every sufficiently
long countdown displays the word before reaching zero.
\end{proof}

\step{Equivalence}
Fix $\lambda\geq\omega$ and $3\leq k\leq\omega$. In $\ZF$ the
existence of a countdown as in Lemma~\ref{lem:color} is equivalent
to each of the assertions about words in Theorem~\ref{main:partition}
and Corollary~\ref{cor:proper}, and to the existence of a two-coloring
of the infinite subsets of $\lambda$ realizing every finite binary
word infinitely often on every forward orbit.

The preceding proofs give all three colorings, taking parity for
the binary case. Conversely, apply the given coloring to the first
$\omega$ members of each set. This restriction commutes with $S$.
Let $d(a)$ count the shifts to the first $1$ in the binary case
and to the first $2$ otherwise. Thus $d(Sa)=d(a)-1$ if $d(a)>0$.
For each $r$ we get $r,\ldots,0$ infinitely often from $0^r1$ in
the binary case and from $r$ alternating zeros and ones followed
by $2$ otherwise.

\step{Sharpness}
Two colors need not suffice in Corollary~\ref{cor:proper}.
In Truss's model $N_{\aleph_1}$ of $\ZF+\WOC$ the shift graph on
$[\lambda]^\alpha$ has chromatic number three whenever
$\omega\leq\alpha\leq\lambda$.

Indeed, $N_{\aleph_1}$ is $L(\mathbb R)$ as computed in the full
Cohen extension. Each proper initial segment of the generic sequence
can be coded by a real, and every real appears in a proper initial
extension. See Ryan-Smith \cite[published version, proof of
Proposition~3.19]{RS} and Chen
\cite[Theorem~3.1(1), (4) and Lemma~3.2]{Chen}.
As Di Prisco \cite[\S4, p.~4]{DP} observes, in this model every
two-coloring of $[\omega]^\omega$ is constant on some family
$\{a:A\subseteq a\subseteq B\}$ with $A\subseteq B\subseteq\omega$
and both $A$ and $B\setminus A$ infinite. See also Laguzzi
\cite[proof of Proposition~4.6]{Lag}.

But a proper two-coloring of the shift graph changes color on
adjoining any one point. For $a\in[\omega]^\omega$ and
$m\in\omega\setminus a$, put $t=|a\cap m|$. Then
$S^ta=S^{t+1}(a\cup\{m\})$, so alternation gives opposite
colors to $a$ and $a\cup\{m\}$.
Taking $a=A$ and $m\in B\setminus A$ gives a contradiction.
Lupini \cite[proof of Lemma~5.3]{Lupini} uses the same one-point
argument. A similar parity count occurs in Shani
\cite[proof of Proposition~5.1]{Shani}.

Finally, $a\mapsto a\cup[\omega,\alpha)$ embeds the shift graph on
$[\omega]^\omega$ in that on $[\lambda]^\alpha$ and commutes with $S$.
The upper bound follows by restriction from Corollary~\ref{cor:proper}.

\par\endgroup
\step{Another proof of the three-color bound}
At $\omega$ a well-orderable unbounded family suffices in $\ZF$.
Identify infinite subsets of $\omega$ with their increasing
enumerations.
For $x\in[\omega]^\omega$ put
\[
   D_x=\{y\in[\omega]^\omega:y(n)\leq x(n)
                    \text{ for infinitely many }n\}.
\]
Todor\v cevi\'c and Vidny\'anszky \cite[Lemma~4.5]{TV} give a
Borel three-coloring of the shift graph on $D_x$, uniformly in $x$.
They credit the observation on nondominating sets to Di Prisco
and Todorcevic \cite[Proposition~5.3 and Corollary~5.1]{DPT15}.

The proof of Lemma~4.5 works in $\ZF$. Put $x(-1)=0$ and
$I_n=[x(2n{-}1),x(2n{+}1))$. For $y\in D_x$ infinitely many $I_n$
contain at least two points of $y$. Otherwise
$|y\cap[0,x(2n+1)]|\leq n+C$ for some constant $C$ and all $n$,
so $y(2n)>x(2n+1)$ for all large $n$, contrary to $y\in D_x$.

Mark an infinite set if the first interval it meets contains an
even number of its points. No two consecutive tails are marked.
Every $y\in D_x$ reaches a mark by shifting to the penultimate
point of $y$ in such an $I_n$. On $D_x$ give marked sets color
$2$ and unmarked sets the parity of the distance to the next
marked tail, which may lie outside $D_x$. Each shift between
unmarked sets reduces this distance by one.

For $y\in[\omega]^\omega$ take the first strictly increasing
function $x=f_\xi$ from the proof of Lemma~\ref{lem:color}
with $S^jy\in D_x$ for \emph{every} $j<\omega$.
Indeed, some $x$ satisfies $x(n)>y(2n)$ infinitely often, and
$y(n+j)\leq y(2n)$ for $n\geq j$. Since $Sy\in D_x$ implies
$y\in D_x$, we select the same $x$ for $y$ and $Sy$. Thus using
its coloring at $y$ gives a proper three-coloring.

\step{Shani's question}
Let $x\in 2^{\omega\times\omega}$ be Cohen-generic over a ground
model $V$ of $\ZFC$, using finite partial functions ordered by
extension, with stronger conditions smaller. Following Shani
\cite[Definition~3.1 and the following paragraph]{Shani}, put
\[
 x_n=x\res((\omega\setminus n)\times\omega),\qquad
 M=\bigcap_{n<\omega}V[x_n].
\]
Then $M\models\ZF$. On $\Pow(\omega)$ join each nonempty $a$ to
$a\setminus\{\min a\}$.
Shani \cite[Proposition~5.1, Question~5.3 and Remark~5.4]{Shani}
ruled out two colors in $M$, gave a three-coloring of a subgraph
and asked for the chromatic number of the whole graph.

Lupini \cite[Theorems~C and~5.4]{Lupini} proved that it is three.
He used a well-ordered family of ground-model sets splitting every
infinite subset of $\omega$ \cite[Lemmas~5.1--5.2]{Lupini}.
We give another proof of the upper bound.

Although $\WOC$ fails in $M$ \cite[Claim~3.5 and Lemma~3.6]{Shani},
the family $(\omega^\omega)^V$ is well-orderable there by a
ground-model well-ordering. It is unbounded in $M$ since even the
full Cohen extension adds no dominating real (see also
\cite[the paragraph before Claim~3.5]{Shani}).

Indeed, let $p$ force $\dot{g}\in\B$. In $V$ list the conditions
below $p$ as $\pair{q_n:n<\omega}$, each infinitely often.
For each $n$ take an extension of $q_n$ deciding $\dot{g}(n)$
and let $f(n)$ be one more than the value decided. For each $j$ it is dense below $p$ to force
$f(n)>\dot{g}(n)$ for some $n\geq j$. Thus $p$ forces that
$\dot{g}$ does not eventually dominate $f$.

Apply Lemma~\ref{lem:color} in $M$ with $b^\omega_i=i$ and use
the proof of Corollary~\ref{cor:proper}. The resulting proper
three-coloring of $[\omega]^\omega$ realizes every finite proper word
over three colors infinitely often on every forward orbit.
Color finite sets by parity of size. No edge joins a finite set
to an infinite one. The $D_x$ argument also gives the upper bound.

\step{Other related results}
In contrapositive form, Theorem~3 of Di Prisco and Todorcevic
\cite{DPT} says that finite chromatic number implies
$\omega\nrightarrow[\omega]^\omega_\omega$. They allow countable
choice. Under $\WOC$ the argument of Kleinberg and
Seiferas gives the ordinal case. Give $a$ the color of
$\{i:[b^\zeta_i,b^\zeta_{i+1})\cap a\ne\emptyset\}$, with $\zeta$
as above. For any infinite subset of these indices, keep
$a\setminus\zeta$ and the least point of $a$ in each selected
interval. This preserves $\zeta$ and the order type.

Hou \cite[\S4.4]{Hou} treats cofinite subsets for measurable
colorings. Theorem~\ref{main:partition} uses only successive tails
and prescribes whole words. Compare the countdowns and intervals
for fixed $r$ in Greb\'ik and Higgins
\cite[Lemma~3.4 and Claim~3.5]{GreH}.

\newpage
\section{Domination over an infinite tail}\label{sec:tail}

We shall use the following observation of Hjorth. There is no
sequence $\pair{d_n:n<\omega}$ of members of $\B$ such that, for
each $n$, $d_n$ eventually dominates every function in $\B$
constructible from the tail $\pair{d_{n+1},d_{n+2},\ldots}$.
Brendle \cite[pp.~6--7]{Brendle} records this observation of Hjorth
with the tail in its given order. He derives it from an inequality
between relativized Church--Kleene ordinals
\cite[Theorem~0.5]{Brendle}. See also Burke and Kada
\cite[\S1]{BK}, who use the set of later terms, and Robinson
\cite[Fact~2.9]{Robinson}, who uses the ordered sequence.

We give a direct proof in $\ZF$ using only bounds on branches.
The point in applying K\"onig's lemma is to fix a finite initial
segment first. An eventual bound alone leaves the first entries
unrestricted.

Fix a recursive bijection $(i,j)\mapsto\pair{i,j}$ from
$\omega\times\omega$ onto $\omega$. Code the tail beginning at $n$ by
\[
                  y_n(\pair{i,j})=d_{n+i}(j).
\]
The oracles $y_n$ and $d_n\oplus y_{n+1}$ compute one another.

\begin{lemma}\label{lem:tail}
There is no sequence $\pair{d_n:n<\omega}$ in $\B$ such that,
for every $n$, each ill-founded $y_{n+1}$-recursive tree on
$\omega$ has a branch $b\leq^*d_n$.
\end{lemma}

\begin{proof}
Let $\sigma(y)$ be the supremum of the ranks of the roots of
all well-founded $y$-recursive trees on $\omega$. We take trees to
be subsets of $\omega^{<\omega}$ containing the empty sequence
and closed under initial segments. Ranks are taken with proper
extensions below their initial segments. Each root rank is strictly
less than $\sigma(y)$, since we can add a new root. In $\ZF$ a tree
on $\omega$ with no branch is well-founded. Otherwise there would
be a nonempty set of nodes in which every node has a proper
extension in the set. Repeatedly taking the first such extension
in a fixed enumeration of the finite sequences would give a branch.

We claim that if every ill-founded $y$-recursive tree has a branch
eventually bounded by $d$, then
\begin{equation}\label{eq:jump}
                     \sigma(y\oplus d)>\sigma(y).
\end{equation}

First construct a sequence $T_e^y$ of trees with membership uniformly
decidable from $y$ and with the ranks of the well-founded members
cofinal in $\sigma(y)$. For this purpose a node of length $k$ of
$T_e^y$ consists of pairs $(a_i,u_i)$, $i<k$, coded by natural
numbers. For each $i<k$ require that the $e$th program with
oracle $y$ accept $\pair{a_0,\ldots,a_i}$ within $u_i$ steps.
This bounded test defines a tree for every $e$, even if the program
is partial. If the program decides membership in a well-founded tree $T$,
then projection onto the first coordinates maps nodes to nodes
of $T$, preserving proper extension. In the other direction we
can embed $T$ in $T_e^y$ using least accepting times. Thus the two ranks agree.

Let $\pair{s_j:j<\omega}$ be a recursive enumeration of the
finite sequences of natural numbers. Write $R(e,j,m)$ if there
is no $t\in T_e^y$ of length $|s_j|+m$ such that $s_j\subseteq t$ and
$t(i)\leq d(i)$ for $|s_j|\leq i<|t|$. The bound applies to
the code of the pair $(a_i,u_i)$. This is a finite test
relative to $y\oplus d$. We have
\begin{equation}\label{eq:wf}
 T_e^y\text{ is well-founded}\quad\Longleftrightarrow\quad
                 (\forall j)(\exists m)\ R(e,j,m).
\end{equation}
Indeed, fix the initial segment $s_j$. If $T_e^y$ is
well-founded, the finitely branching tree of allowed extensions of
$s_j$ has finite height by K\"onig's lemma. This use of the lemma
requires no choice. If there were arbitrarily long extensions,
we could repeatedly take the least next entry still allowing
arbitrarily long extensions. Conversely, if $T_e^y$ is ill-founded,
take an initial segment $s_j$ of a branch beyond which the bound
$d$ holds. For that $j$ there is no such $m$.

Now form a single $(y\oplus d)$-recursive tree $S$. Its root has
one immediate successor for each $e$. Below that successor a node
of length $k$ relative to it consists of two sequences
$t\in T_e^y$ and $\pair{m_j:j<k}$, both of length $k$, paired
coordinate by coordinate. Require $R(e,j,m_j)$ for every $j<k$.
A branch of $S$ would give both a branch of some $T_e^y$ and
witnesses to the right side of \eqref{eq:wf} for the same $e$.
Thus $S$ is well-founded. Every well-founded $T_e^y$ embeds below
its corresponding successor by use of the least witnesses $m_j$.
The root of $S$ has rank at least $\sigma(y)$, proving
\eqref{eq:jump}.

Mutually computable oracles give the same recursive trees.
Thus $\sigma(y_n)=\sigma(y_{n+1}\oplus d_n)$, and
\eqref{eq:jump} gives $\sigma(y_n)>\sigma(y_{n+1})$ for every
$n$, which is impossible.
\end{proof}

To recover Hjorth's observation, note that an ill-founded
$y$-recursive tree has a branch in $L[y]$. Otherwise $L[y]$
would supply a rank function, which would still witness
well-foundedness in $V$. Thus domination over $L[y_{n+1}]$
would give the hypothesis ruled out by Lemma~\ref{lem:tail}.

\subsection*{Relative ordinal definability}
Myhill and Scott \cite{MS} showed that G\"odel's class $\OD$ of
ordinal definable sets is definable without parameters in $\ZF$.
Write $\OD_p$ for the class of sets definable from a fixed set
$p$ and finitely many ordinals. In $\OD_{p,x}$ we also allow
$x$ itself as a parameter. Allowing $x$ does not give us its
elements as separate parameters.

The Myhill--Scott method gives uniform definitions in $\ZF$ of
the relations $y\in\OD_p$ and $y\in\OD_{p,x}$, using reflection
to and satisfaction in $V_\theta$. A code specifies $\theta$,
a formula, and a finite tuple of ordinals below $\theta$. We
require the permitted set parameters to belong to $V_\theta$ and
the formula to define a unique object there from those parameters
and the tuple.

The relation between a code, its parameters and the object it
defines is uniformly definable by satisfaction in
$V_\theta$. Since $\theta$ itself is an ordinal, this gives a
definition in $V$ from the permitted set parameters and ordinals.
Conversely, for each fixed formula defining an object in $V$,
reflection gives such a code.

Order the codes first by $\theta$, then by formula number, then by tuple length,
and finally lexicographically on tuples of the same length. This order
provides a least code for every definable object, uniformly in the
permitted parameters. Consequently every set of members of $\OD_p$
is well-orderable. The same conventions apply to several parameters.

Here is the use we make of the infinite tail in
Lemma~\ref{lem:tail}. Fix a nonempty set $X$ and a parameter $p$
such that $X\in\OD_p$. Let
\[
 \A_p(X)=\{A\subseteq X\times\B:A\ne\emptyset
                                      \text{ and }A\in\OD_p\}.
\]

\begin{prop}\label{prop:hit}
Suppose $x\in X$ and every member of $\A_p(X)$ contains a pair
in $\OD_{p,x}$. Then $\B\cap\OD_{p,x}$ is unbounded.
\end{prop}

Robinson \cite[proof of Theorem~4.4]{Robinson} combines Hjorth's
observation with a theorem of Shelah. In $\ZFC$, if $\kappa$
is a singular strong limit cardinal of uncountable cofinality,
there is a single $x\subseteq\kappa$ such that every subset of
$\kappa$ is definable from $x$ and ordinals
\cite[\S2]{CFMRS}. In Section~\ref{sec:cover} we shall need a
version of the coding argument for one well-orderable family.

In the proofs of Theorems~3.1 and~4.4 of \cite{Robinson}, a
canonical choice of the next parameter and a dominating function
allows one to recover an entire tail. Here the hypothesis on
$\A_p(X)$ supplies the required pairs. We choose among them by
least definition codes relative to the current parameters.

\begin{proof}
Let $C$ be the set of all $u\in X$ such that every member of
$\A_p(X)$ contains a pair in $\OD_{p,u}$. Then $C\in\OD_p$.
Put $x_0=x$, so that $x_0\in C$ by hypothesis. Suppose for a
contradiction that $d^*$ bounds $\B\cap\OD_{p,x_0}$. Form the set
\[
 D=\{(u,d)\in C\times\B:
            (\forall f\in\B\cap\OD_{p,u})\ f\leq^*d\}.
\]
Since $(x_0,d^*)\in D$ and $D\in\OD_p$, we have $D\in\A_p(X)$.

For each $u\in C$, let $F(u)$ be the pair in $D$ with the least
definition code relative to $p,u$ among those pairs that have
such a code. The defining property of $C$ guarantees that there
is one. Since the least-code rule is uniform in $u$,
$F$ itself is definable from $p$ and ordinals alone.
Starting at $x_0$, set
\[
                      (x_{n+1},d_n)=F(x_n).
\]
Each $x_{n+1}$ belongs to $C$, so the recursion continues.

Starting the very same recursion at $x_{n+1}$ gives the entire
sequence of subsequent outputs. Thus the real $y_{n+1}$ coding
$\pair{d_{n+1},d_{n+2},\ldots}$ belongs to $\OD_{p,x_{n+1}}$.
Every ill-founded $y_{n+1}$-recursive tree has a branch in that
class. At each step take the least successor that has an infinite
continuation. Since $(x_{n+1},d_n)\in D$, this branch is eventually
bounded by $d_n$. This contradicts Lemma~\ref{lem:tail}.
\end{proof}

The uniformity of $F$ is the reason for making the definition of
$C$ refer to \emph{all} the sets in $\A_p(X)$. Knowing that the
individual terms of a tail are definable from a parameter would
not in general give a definition of the sequence from that parameter.

\begin{cor}\label{cor:criterion}
Suppose that $X$ is nonempty and ordinal definable. Assume that
each well-orderable $W\subseteq X\times\B$ is contained in
$\OD_q$ for some $q\in X$. If $\WOC$ holds, then for some $q\in X$,
$\B\cap\OD_q$ is unbounded.
\end{cor}

\begin{proof}
Use $p=\emptyset$. The family $\A_p(X)$ is well-orderable by
least definition codes. By $\WOC$ it has a choice function. Its
range $W$ is well-orderable by first occurrences. Thus there is
a single $q\in X$ with
$W\subseteq\OD_q$. Apply Proposition~\ref{prop:hit} with $x=q$.
\end{proof}

\section{Covering a well-orderable family}\label{sec:cover}

We now find a set $X$ to which Corollary~\ref{cor:criterion}
applies. We use the ranks of Galvin and Hajnal \cite{GH} in the
form developed by Shelah \cite[Explanation~0.5 and Claims~0.11,
0.12(1) and 0.14(2)]{Sh}, using the published numbering.
In the proof of Claim~3.1 on p.~651 of \cite{Sh}, Shelah
represents a branch by ordinal codes for its initial segments.
Here we use their positions in well-ordered sets. We aim to cover a
given well-orderable family of branches. This allows us to
well-order just the initial segments and the auxiliary sets
that occur in that family.

\subsection*{Ranks}
Assume $\DC$ and let $\mu=\omega_1$. Then $\mu$ is regular, since
countable choice implies that a countable union of countable sets
is countable. Fix a nonzero ordinal $\theta$. For each unbounded
$A\subseteq\mu$ put
\[
 g<_A f\quad\Longleftrightarrow\quad
       (\exists j<\mu)(\forall i\in A\setminus j)\ g(i)<f(i)
 \qquad(f,g\in{}^\mu\theta).
\]
An infinite descending sequence would give an infinite descent
of ordinals at any $i\in A$ above all the countably many least
thresholds $j$. By $\DC$, $<_A$ is well-founded. Denote the
rank of $f$ in this relation by $r_A(f)$.

\begin{lemma}\label{lem:min}
If $A,B\subseteq\mu$ are disjoint and unbounded, then
\[
             r_{A\cup B}(f)=\min\{r_A(f),r_B(f)\}.
\]
Changing a domain by a bounded set has no effect on the rank.
\end{lemma}

\begin{proof}
Restricting the domain of comparison enlarges the predecessor
relation. This gives the inequality from left to right. For
the converse we prove by induction on $\alpha$, simultaneously
for all $f$, that if both ranks on the right are at least
$\alpha$, then so is the rank on the left.

Only the successor step requires proof. Suppose both ranks
are at least $\beta+1$. Take $g<_A f$ and $h<_B f$ with
$r_A(g),r_B(h)\geq\beta$. Define $k$ to be $g$ on $A$, $h$ on
$B$, and zero elsewhere. Since the $<_A$-predecessors of a
function depend only on its restriction to $A$, we have
$r_A(k)=r_A(g)$, and similarly $r_B(k)=r_B(h)$. By induction,
$r_{A\cup B}(k)\geq\beta$. But $k<_{A\cup B} f$, as required.
The last assertion follows from the definition of $<_A$.
\end{proof}

For $f\in{}^\mu\theta$ let
\[
 E_f=\{A\subseteq\mu:A\text{ is unbounded and }r_A(f)=r_\mu(f)\}.
\]
Whatever the size of $\theta$, we have $E_f\subseteq\Pow(\mu)$.
For the co-bounded filter $D$ on $\mu$, the rank ideal $J[f,D]$
described by Shelah \cite[Explanation~0.5, p.~625]{Sh} consists
of the bounded sets and the unbounded sets $A$ with
$r_A(f)>r_\mu(f)$. Thus $E_f$ is its complement in $\Pow(\mu)$.

For $f\in{}^\mu\theta$, enlarging the range bound from $\theta$
to any ordinal $\theta'\geq\theta$ leaves $r_A(f)$ unchanged.
Indeed, any predecessor of $f$ on $A$ in ${}^\mu\theta'$ can
be set equal to zero off $A$ and on the bounded exceptional
part of $A$ without changing its predecessors. The resulting
function belongs to ${}^\mu\theta$. The assertion follows by
induction on rank.

\begin{lemma}\label{lem:separate}
If $r_\mu(f)=r_\mu(g)$ and $E_f=E_g$, then $f$ and $g$ agree on
an unbounded subset of $\mu$.
\end{lemma}

\begin{proof}
Otherwise a tail of $\mu$ is partitioned into the sets where
$f<g$ and $g<f$. By Lemma~\ref{lem:min}, after we discard any
bounded piece, some remaining piece $A$ belongs to $E_f$.
Then $A\in E_g$, so $r_A(f)=r_A(g)$. This contradicts the
strict comparison on $A$.
\end{proof}

\subsection*{The cover}
Fix an ordinal $\gamma\geq\mu$ and put
\[
       \delta=\gamma+\mu,\qquad X=V_{\delta+1}=\Pow(V_\delta),
       \qquad Z=X\times\B .
\]
The addition is ordinal addition. For $z=(x,d)\in Z$ set
\[
            \pi_i(z)=(x\cap V_{\gamma+i},d)\qquad(i<\mu).
\]
If $z\ne z'$, then $\pi_i(z)\ne\pi_i(z')$ for all sufficiently
large $i$.

The projections have rank below $\delta$, and the index set
has uncountable cofinality. Both facts will be used. With only
$\omega$ coordinates, eventual strict inequality admits an
infinite descent, as witnessed by $f_n(i)=\max\{i-n,0\}$.

\begin{theorem}[Covering lemma]\label{thm:cover}
Assume $\DC$. For every well-orderable $W\subseteq Z$, there exist
$q\in X$ and a well-ordered set $(C,\preceq)$ in $\OD_q$ such that
\[
                         W\subseteq C\subseteq Z.
\]
In particular, $W\subseteq\OD_q$. The same conclusions hold with
$X$ in place of $Z$.
\end{theorem}

\begin{proof}
Fix a well-order of $W$. For each $i<\mu$ give $\pi_i[W]$ the
order of first occurrence, and let $L_i$ be the resulting
well-ordered set. We record its field and its non-strict order relation.
In particular, we need not record a function whose domain is
the order type of $L_i$.

With Kuratowski pairs, $\pi_i(z)$ has set-theoretic rank at
most $\gamma+i+2$. The ranks of the field and the relation of
$L_i$ are at most $\gamma+i+3$ and $\gamma+i+5$, respectively.
Thus $L_i$ has rank at most $\gamma+i+7$ and $\pair{i,L_i}$
has rank at most $\gamma+i+9<\delta$. It follows that
\[
                    q_1=\{\pair{i,L_i}:i<\mu\}\in X.
\]
The ranks of these pairs can be cofinal in $\delta$.

Let $\theta=\sup_{i<\mu}(\ot(L_i)+1)$, where $\ot$ denotes order
type. Let $T$ consist of the $z\in Z$ for which $\pi_i(z)$ belongs
to the field of $L_i$ for every $i<\mu$. For $z\in T$ define
$f_z(i)$ to be the ordinal position of $\pi_i(z)$ in $L_i$.
Since any two distinct members of $T$ have eventually different
projections, Lemma~\ref{lem:separate} shows that the map
\begin{equation}\label{eq:injection}
       z\longmapsto(\rho_z,E_z)=\bigl(r_\mu(f_z),E_{f_z}\bigr)
                    \qquad(z\in T)
\end{equation}
is one-to-one. Both $T$ and the map are definable from $q_1$
and ordinals.

We have $W\subseteq T$. We only need a well-order of the $E_z$ that
occur in $W$. Return to the given well-order of $W$ and
give $\{E_z:z\in W\}$ the order of first occurrence. Call this
well-ordered set $L_*$. Since each $E_z$ is a subset of
$\Pow(\mu)$, its rank is at most $\mu+1$. Thus $L_*$ has rank
at most $\mu+6$ and $\pair{\mu,L_*}$ has rank at most
$\mu+8<\delta$. Hence
\[
                     q=q_1\cup\{\pair{\mu,L_*}\}\in X.
\]
Now let $C$ consist of all $z\in T$ for which $E_z$ is in the
field of $L_*$. Order $C$ lexicographically by $\rho_z$ and then
by the position of $E_z$ in $L_*$. By \eqref{eq:injection} this
is a well-order, and $W\subseteq C$. The ordered set is definable
from $q$ and $\gamma$, so each member of $C$ is definable from
$q$, $\gamma$ and its ordinal position.

For $W\subseteq X$, attach the constant zero function as a second
coordinate, apply the result for $Z$, and project the cover back
to $X$, using first occurrences.
\end{proof}

The conclusion $W\subseteq\OD_q$ concerns the individual members
of $W$. The argument does not give $W\in\OD_q$. It is precisely
the option of including additional elements in $C$ that lets us
dispense with a code for $W$ itself.

\subsection*{A first proof of Theorem~\texorpdfstring{\ref{main:unbounded}}{A}}
We recall Jensen's proof that $\WOC$ implies $\DC$
\cite[Theorem~8.2 and \S8.4]{Jech}. Suppose a
relation $R$ on a set $a$ has no infinite descending sequence.
Its restriction to each well-orderable subset is well-founded,
since otherwise we could repeatedly take least predecessors
in a subset without a minimal element.

For $x\in a$ the possible ranks of $x$ in restrictions to
well-orderable sets containing $x$ form a set of ordinals by
Replacement. For each such rank use $\WOC$ to choose a witnessing
set together with a well-order of it. Their union is well-ordered
by assigning each point to the first witness containing it and
using that witness's order within each group. Enlarging the
domain cannot lower ranks, so the rank of $x$ in this union is
the largest possible. If $y\,R\,x$, adjoining $x$ to a
witness for the largest rank of $y$ shows that the largest
rank of $x$ is strictly greater. Thus $R$ is well-founded.
This proves $\DC$ in its contrapositive form.

\begin{proof}[First proof of Theorem~\ref{main:unbounded}]
Assume $\WOC$ and take $\gamma=\mu=\omega_1$. By the covering
lemma, $X=V_{\omega_1+\omega_1+1}$ satisfies the hypothesis of
Corollary~\ref{cor:criterion}. Hence for some $q\in X$ the
well-orderable family $\B\cap\OD_q$ is unbounded.
\end{proof}

\begin{cor}\label{cor:generic}
Assume $\WOC$. There is a set-generic extension of $\HOD$ inside
$V$ whose family of functions from $\omega$ to $\omega$ is
unbounded in $V$.
\end{cor}

\begin{proof}
Let $q$ be as in the first proof of Theorem~\ref{main:unbounded} and
let $\HOD_q$ consist of the sets hereditarily in $\OD_q$.
We allow $q$ as a single parameter, so $q$ itself need not
belong to $\HOD_q$. We have $\B\cap\HOD_q=\B\cap\OD_q$,
since the members of a function
in $\B$ are hereditarily finite. Since $q$ need not be a set of
ordinals, we give the argument for Vop\v enka's theorem in this
setting. See Goldberg \cite[arXiv version, Lemma~3.5]{Goldberg}
for the statement in this generality.

Put $H=\HOD^V$ and $X=V_{\omega_1+\omega_1+1}$. In $V$ enumerate
the nonempty ordinal definable subsets of $X$ without repetition
as $\pair{A_\xi:\xi<\kappa}$ in order of least definition codes.
Use the forcing $\mathbb P$ on $\kappa$ given by
\[
      \xi\leq_{\mathbb P}\eta\quad\Longleftrightarrow\quad
                       A_\xi\subseteq A_\eta .
\]
The order relation is ordinal definable and is a set of pairs
of ordinals. Thus $\mathbb P\in H$, even though the enumeration
need not belong to $H$. Put $G=\{\xi<\kappa:q\in A_\xi\}$.
Finite intersections show that $G$ is a filter. If $D\in H$ is
dense, then $\bigcup_{\xi\in D}A_\xi=X$, since otherwise the
complement would be a nonempty ordinal definable set contradicting
density. Thus $G$ is $\mathbb P$-generic over $H$.

For a name $\tau\in H$, the value $\tau^G$ is definable from
$\tau$ and $G$, both in $\OD_q$. Each member of $\tau^G$ is
itself the value of a subname in $H$. Hence $H[G]\subseteq\HOD_q$
by induction on names.

Conversely, let $a\subseteq\lambda$ belong to $\OD_q$. Fix a
definition code for $a$ relative to $q$ as in
Section~\ref{sec:tail}. Let $\varphi(\nu,x)$ say that $x$ belongs
to the $V_\theta$ specified by the code and that, with parameter
$x$, the code defines a unique object there and $\nu$ belongs
to that object. To each $\nu<\lambda$ assign the index of
$\{x\in X:\varphi(\nu,x)\}$ if this set is nonempty, and $\kappa$
otherwise. By uniform definability of satisfaction for set
structures, this function is ordinal definable. As a function
between ordinals it therefore belongs to $H$. Its inverse image
of $G$ is $a$, so $a\in H[G]$.

Finally, for any $a\in\HOD_q$, the transitive closure of $\{a\}$
is well-ordered by least definition codes relative to $q$. Its
membership relation in this enumeration, together with the
position of $a$, can be coded by a set of ordinals in $\OD_q$.
Decoding and collapsing in $H[G]$ recovers $a$. Thus
$H[G]=\HOD_q$ with $G\in V$.
\end{proof}

\newpage
\subsection*{A second (combinatorial) proof of Theorem~\texorpdfstring{\ref{main:unbounded}}{A}}
We shall define a decreasing sequence of subsets of $Z$.
Compare Robinson's decreasing relations
\cite[proofs of Theorems~3.1 and~4.4]{Robinson}. At a successor stage
Robinson requires domination over an inner model. Here we use
the ranks and projections of this section and require domination
of a single function assigned to an infinite tail. The following
lemma will ensure that each nonempty set in the sequence shrinks.

Write $\mathcal B=\B$ and let $\operatorname{sh}$ drop the first
term of a sequence in $\mathcal B^\omega$.

\begin{lemma}\label{lem:shift}
In $\ZF$ there is a function $b:\mathcal B^\omega\to\mathcal B$
such that no $y=(d_0,d_1,\ldots)$ satisfies
\[
            b(\operatorname{sh}^{n+1}y)\leq^*d_n
                         \qquad\text{for all } n<\omega .
\]
\end{lemma}

\begin{proof}
Fix a recursive bijection $(a,m)\mapsto[a,m]$ from $\omega\times\omega$
onto $\omega$. We define trees $T(y)\subseteq\omega^{<\omega}$
simultaneously for all $y\in\mathcal B^\omega$ by recursion on
node length. Put the empty sequence in every tree.
For $y=(d_0,d_1,\ldots)$ and $y'=\operatorname{sh}y$, the nodes
of length $k+1$ in $T(y)$ are precisely the sequences
\[
               (0,[a_0,m_0],\ldots,[a_{k-1},m_{k-1}])
\]
satisfying the following two conditions.
\begin{enumerate}
\item $(a_0,\ldots,a_{k-1})\in T(y')$.
\item For each $j<k$ with $m_j\leq k$, there is no $t\in T(y')$
of length $m_j$ with $t(i)\leq d_0(i)+j$ for all $i<m_j$.
\end{enumerate}
The restriction $m_j\leq k$ postpones each test until the level
it concerns has been defined. Shortening a node preserves (1)
by induction and can only remove requirements in (2).

If $T(y)$ has a branch, let $b(y)$ be its leftmost branch.
At each step take the least next entry for which the resulting
initial segment lies on a branch of $T(y)$.
Otherwise let $b(y)$ be the zero function.

Fix $y=(d_0,d_1,\ldots)$ and put $T_n=T(\operatorname{sh}^n y)$.
Suppose $T_n$ has a branch
\[
                      (0,[a_0,m_0],[a_1,m_1],\ldots).
\]
By (1), $(a_0,a_1,\ldots)$ is a branch of $T_{n+1}$.
In fact, \emph{no} branch $f$ of $T_{n+1}$ satisfies $f\leq^*d_n$.
Otherwise choose $j$ large enough to absorb the finitely many
exceptions, so that $f(i)\leq d_n(i)+j$ for all $i$. At
$k=\max\{j+1,m_j\}$, condition (2) on the original branch
excludes $f\res m_j$. In particular, the branch selected by $b$
satisfies $b(\operatorname{sh}^{n+1}y)\not\leq^*d_n$, whether or
not it is the projected branch.

It remains to show that some $T_n$ has a branch. Suppose none
does. For each $n,j$ consider the subtree of $T_{n+1}$ consisting
of the nodes $t$ with $t(i)\leq d_n(i)+j$ for all $i<|t|$.
This subtree is finitely branching and has no branch. Thus it
omits some level. Otherwise, starting at the root, we could
repeatedly take the least immediate successor with arbitrarily
long extensions, since there are only finitely many successors.

Let $m_{n,j}$ be the least omitted length. By recursion on $i$
define, simultaneously for all $n$,
\[
              c_n(0)=0,\qquad c_n(i+1)=[c_{n+1}(i),m_{n,i}].
\]
Induction on $k$ gives $c_n\res k\in T_n$ for every $n$.
At length $k+1$, (1) follows from the induction hypothesis at
$n+1$ and (2) from the definition of $m_{n,j}$. Thus $c_0$ is
a branch of $T_0$, a contradiction.
\end{proof}

The same argument proves Lemma~\ref{lem:tail}. With oracle $y_n$
as in Section~\ref{sec:tail}, a single program decides whether
$s\in T_{n+r}$, reading $d_{n+r}(i)=y_n(\pair{r,i})$. It terminates
by induction on $|s|$, since both tests use shorter nodes at shift
$r+1$ and (2) is a finite search. No computation of $b$ is needed.
Some $T_N$ has a branch, and by (1) so does every later tree.
Thus for every $n\geq N$, $T_{n+1}$ is an ill-founded
$y_{n+1}$-recursive tree with no branch $f\leq^*d_n$.

\newpage
We next extract a single function from the construction in
Theorem~\ref{thm:cover}. We shall need its values at all $u\in X$
before we know which well-orderable set we wish to cover.

\begin{cor}\label{cor:coverfunction}
Assume $\DC$. For each $\gamma\geq\mu$ there is a function
$u\mapsto(C_u,\preceq_u)$ on $X$, definable from $\gamma$,
whose values are well-ordered subsets of $Z$ and such that every
well-orderable $W\subseteq Z$ is contained in some $C_u$.
\end{cor}

\begin{proof}
Call $u\in X$ a code if it is a function with domain $\mu+1$,
each $L_i=u(i)$ for $i<\mu$ is a well-ordered subset of $\pi_i[Z]$,
and $L_*=u(\mu)$ is a well-ordered subset of $\Pow(\Pow(\mu))$.
As in Theorem~\ref{thm:cover}, each entry records the underlying
set together with its non-strict well-order.
Assign the empty ordered set to every $u$ that fails these tests.

For a code, form $\theta$, $T$ and the functions $f_z$ for $z\in T$
from the $L_i$ as in the proof of Theorem~\ref{thm:cover}, using
the same $\theta$ for all ranks within the code. We need no
assumption that the entries of $u$ came from a common $W$.
Distinct members of
$T$ have eventually distinct projections, hence eventually distinct
positions. Thus Lemma~\ref{lem:separate} gives the injection
\eqref{eq:injection} for every code. Keep in $C_u$ those $z\in T$
for which $E_z$ belongs to the field of $L_*$. Ordering first by
$\rho_z$ and then by the position of $E_z$ in $L_*$ well-orders
$C_u$. Replacement gives the function. For each well-orderable
$W\subseteq Z$ the $q$ constructed in Theorem~\ref{thm:cover}
passes the tests and gives exactly the ordered cover constructed
there. Thus $W\subseteq C_q$.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{main:unbounded}]
Assume $\WOC$. By Jensen's argument above, $\DC$ holds. Take
$\gamma=\mu$ and fix the function of Corollary~\ref{cor:coverfunction}.
Let $b$ be as in Lemma~\ref{lem:shift}. The rest of the proof works
under $\WOC$ for any nonempty $X$ with $Z=X\times\mathcal B$ and
a single function supplying the indicated covers.

For $S\subseteq Z$ define $F_S:X\to Z$ as follows. If $C_u\cap S$
is nonempty, let $F_S(u)$ be its $\preceq_u$-least member.
Otherwise put $F_S(u)=(u,0)$, where $0$ denotes the zero function.
Starting at $u_0=u$, put
\[
            (u_{i+1},e_i)=F_S(u_i),\qquad
            y_S(u)=(e_0,e_1,\ldots).
\]
The first coordinate of each output tells us which cover to
use next. Define
\[
      \Phi(S)=\{(u,d)\in S:C_u\cap S\ne\emptyset
                         \ \text{and}\ b(y_S(u))\leq^*d\}.
\]

If $S\ne\emptyset$, then $\Phi(S)\subsetneq S$. Indeed, if
$S=\Phi(S)$, start with $(u_0,d_0)\in S$ and put
$(u_{n+1},d_{n+1})=F_S(u_n)$. If $(u_n,d_n)\in S=\Phi(S)$,
then $C_{u_n}\cap S\ne\emptyset$, so the next pair belongs to
$S$. Thus all the pairs belong to $S$. For $y=(d_0,d_1,\ldots)$
we have
\[
           y_S(u_n)=(d_{n+1},d_{n+2},\ldots)
                          =\operatorname{sh}^{n+1}y.
\]
Membership in $\Phi(S)$ now gives
$b(\operatorname{sh}^{n+1}y)\leq^*d_n$ for every $n$,
contrary to Lemma~\ref{lem:shift}.

Set $S_0=Z$, put $S_{\alpha+1}=\Phi(S_\alpha)$ and take
intersections at nonzero limits. Since $\Phi(S)\subseteq S$, the
sets decrease. We need no monotonicity of $\Phi$. For $\alpha<\beta$ with $S_\alpha\ne\emptyset$
we have $S_\beta\subseteq S_{\alpha+1}\subsetneq S_\alpha$.
Thus the first empty stage $\xi$ occurs before the Hartogs number
of $\Pow(Z)$, since otherwise the stages would give an injection
of that ordinal into $\Pow(Z)$.

By $\WOC$ choose $z_\alpha\in S_\alpha$ for each $\alpha<\xi$.
Their range is well-orderable by first occurrences, so there is
a single $q\in X$ such that $z_\alpha\in C_q$ for every
$\alpha<\xi$. We claim that
\[
                    \pair{b(y_{S_\alpha}(q)):\alpha<\xi}
\]
has unbounded range. If $d$ eventually dominated every term,
induction would give $(q,d)\in S_\alpha$ for all $\alpha\leq\xi$.
Indeed, $(q,d)\in S_0$. At a successor step, $z_\alpha$ witnesses
$C_q\cap S_\alpha\ne\emptyset$ and $b(y_{S_\alpha}(q))\leq^*d$
by assumption. At limits we take intersections. This contradicts
$S_\xi=\emptyset$. The range is well-orderable by first occurrences.
\end{proof}

\newpage
\section{Well-ordered choice in inner models}\label{sec:transfer}

The covering lemma has a further application. It permits us to pass
$\WOC$ to a symmetric extension of $\HOD$ having all the reals of
$V$. In the proof of Corollary~\ref{cor:generic} we allowed a single
set parameter $q$ in addition to ordinal parameters. Here we adjoin
$X$ to $\HOD$ and obtain an inner model containing every member of $X$.

We retain $\mu,\gamma,\delta,X$ and $Z$ from Section~\ref{sec:cover}.
All inner models are transitive, contain all the ordinals, and
satisfy $\ZF$. Statements involving an arbitrary inner model may
be read as schemes for classes definable with set parameters.

Suppose that a well-ordered family of nonempty subsets of $X$
belongs to an inner model $N$ containing $X$. A choice function
for this family in $V$ need not belong to $N$. It suffices to
cover its range by a set well-ordered in $N$. We shall show that
one cover works simultaneously for all such $N$.

\begin{lemma}\label{lem:inner}
Assume $\DC$ in $V$. Fix a well-order of $W\subseteq Z$ in $V$,
and let $q$ and $(C,\preceq)$ be the code and ordered cover
constructed in Theorem~\ref{thm:cover}. Every inner model $N$
with $X\in N$ computes the same $(C,\preceq)$ from $q$ and
$\gamma$. For the particular $\theta$ of that construction,
$N$ and $V$ agree on ${}^\mu\theta$ and on the comparison
ranks used in \eqref{eq:injection}.
In particular, $(C,\preceq)\in N$, whether or not $W\in N$.
The same conclusion holds for $W\subseteq X$.
\end{lemma}

\begin{proof}
Fix such an $N$. Since $X=V_{\delta+1}\in N$, the two models
agree through $V_{\delta+1}$. In particular they agree on
$\mu=\omega_1$, on $\Pow(\mu)$, on the reals and hence on $Z$
and the projections $\pi_i$. From $q\in X$ we recover $q_1$ and
$L_*$ in $N$ by separating off the entry with index $\mu$.
Thus $N$ has the same orders $L_i$ as $V$. Their order types
$\ell_i$ agree, since an isomorphism in $N$ onto an ordinal
remains an isomorphism in $V$.

The ordinal $\theta=\sup_{i<\mu}(\ell_i+1)$ can be large.
The point is that for this particular $\theta$ we have
\[
                  ({}^\mu\theta)^N=({}^\mu\theta)^V .
\]
To see this, work in $N$. We define an injection
$e:\theta\to V_\delta$. For $\alpha<\theta$ let $i$ be the
least index such that $\alpha\leq\ell_i$. If $\alpha<\ell_i$,
let $u$ be the entry at position $\alpha$ in $L_i$ and put
\[
                  e(\alpha)=\pair{i,\pair{0,u}} .
\]
If $\alpha=\ell_i$, put $e(\alpha)=\pair{i,\pair{1,0}}$.
The endpoint tag also covers the case $W=\emptyset$.
By the estimates in Theorem~\ref{thm:cover}, $e(\alpha)$ has
rank at most $\gamma+i+6$. For each $j<\mu$ the pair
$\pair{j,e(\alpha)}$ has rank at most $\gamma+i+8<\delta$.

\begin{samepage}
Now let $f:\mu\to\theta$ belong to $V$. The set
\[
                    \{\pair{j,e(f(j))}:j<\mu\}
\]
is a subset of $V_\delta$, hence belongs to $X$ and therefore
to $N$. Using $e$ in $N$ we recover $f$. This proves the equality
of the two function spaces. Only the values of $e$ and their
tags had to lie in $V_\delta$.\par
\end{samepage}

For each unbounded $A\subseteq\mu$ the two models now have
exactly the same relation $<_A$ on the same set. Its
well-foundedness in $V$ implies its well-foundedness in $N$.
The rank function computed in $N$ satisfies the same recursion
in $V$, so uniqueness gives the same ranks. We have used no
assumption of $\DC$ in $N$.

Consequently $T$, the functions $f_z$, and the map
\eqref{eq:injection} agree in the two models. Since $L_*$ is
already given by $q$, the last step of Theorem~\ref{thm:cover}
gives the same set $C$ with the same well-order.

For $W\subseteq X$, form $W\times\{\vec 0\}$ in $V$, where
$\vec 0$ is the constant zero function. Both models recover
the same ordered cover in $Z$ from $q$ and $\gamma$. Projecting
this cover to $X$ by first occurrences is absolute and requires
no knowledge of $W$ in $N$.
\end{proof}

Blass's axiom of \emph{small violations of choice} ($\SVC$)
\cite[\S4]{Blass} asserts that there is a set $S$ such that every
nonempty set is a surjective image of $\eta\times S$ for some
ordinal $\eta$. We write $\SVC(S)$ when $S$ witnesses this assertion.

\begin{prop}\label{prop:transfer}
Assume $\WOC$ in $V$ and suppose that $N$ is an inner model
with $X\in N$. Then $N$ satisfies choice for all well-ordered
families of nonempty subsets of $X$. If $N\models\SVC(X)$,
then $N\models\WOC$.
\end{prop}

\begin{proof}
Let $\pair{A_i:i<\tau}$ in $N$ be a family of nonempty
subsets of $X$. In $V$ take the range $W$ of a choice function
for this family and well-order it by first occurrences.
Since $\WOC$ implies $\DC$ in $V$, Lemma~\ref{lem:inner} gives
an ordered cover $(C,\preceq)$ in $N$.
Each $A_i\cap C$ is nonempty in $V$ and hence in $N$. Taking its
$\preceq$-least member for each $i$ gives a choice function in $N$.

For the second assertion we give a direct proof of the implication
$(2)\Rightarrow(1)$ in Ryan-Smith \cite[published version,
Proposition~3.2]{RS}.
Work in $N$. Given a nonempty
ordinal-indexed family $\pair{A_i:i<\tau}$ of nonempty sets, take
a surjection $F:\eta\times X\to\bigcup_{i<\tau} A_i$. For each
$i$ take the least $\xi_i<\eta$ for which
\[
                   B_i=\{x\in X:F(\xi_i,x)\in A_i\}
\]
is nonempty. Choose $x_i\in B_i$ by the first assertion. Then
$i\mapsto F(\xi_i,x_i)$ is a choice function.
\end{proof}

\subsection*{Adjoining a set to an inner model}
For an inner model $M$ and an arbitrary set $X$, write $M(X)$
for the least inner model containing $M$ as a subclass and $X$
as an element. We shall also use this construction in
Section~\ref{sec:uniform}, so we record the argument in $\ZF$.

Recall the usual construction \cite[arXiv version, Definition~2]{U}
\[
             M(X)=\bigcup_{\alpha\in\Ord}L(M_\alpha\cup\{X\}),
                    \qquad M_\alpha=V_\alpha^M .
\]
For a base $B$ we start $L(B)$ at the least transitive set
containing $B$ as an element, namely
$L_0(B)=\operatorname{tc}(\{B\})$.

To see why this union is the required inner model,
write $B_\alpha=M_\alpha\cup\{X\}$. The models $L(B_\alpha)$
are increasing, since $M_\alpha\in M_\beta$ for $\alpha<\beta$.
Their union $U$ is transitive, $M\subseteq U$ and $X\in U$.
For each ordinal $\xi$, bound in
$V$ the least indices at which members of $U\cap V_\xi$ occur.
Thus for some $\beta$,
\[
                 U\cap V_\xi=V_\xi^{L(B_\beta)}\in U.
\]
For $y\in U\cap V_\xi$, every subset of $y$ in $U$ belongs to
this same segment. Separating these subsets inside $L(B_\beta)$
gives Power Set in $U$. For any fixed finite list of
formulas, arbitrarily large such segments reflect the list in
$U$. Indeed, close the list under subformulas and iterate
$\omega$ times the operation of passing to the least larger
rank strictly above all least witness ranks in $U$ for existential
subformulas with parameters in the current segment.
These bounds exist by Replacement in $V$,
since $U$ is definable with set parameters. At the supremum,
induction on formulas gives reflection.

For Separation in $U$, take a reflecting segment
$S=U\cap V_\xi=V_\xi^{L(B_\beta)}$ containing the given set $a$
and the parameters. Apply Separation in $L(B_\beta)$ to $a$
with the formula relativized to $S$. For Replacement, suppose
that $\varphi(u,v)$ defines a function on $a$ in $U$, with
parameters understood. Choose $S$ as above to reflect both
$\varphi(u,v)$ and $\exists v\,\varphi(u,v)$. The latter ensures
that every $u\in a$ has a witness in $S$, and the former ensures
that this witness is the value of the function at $u$. Thus
the range is
\[
                  \{v\in S:\exists u\in a\ \varphi^S(u,v)\}.
\]
This set belongs to $L(B_\beta)$ by Separation and hence to $U$.
The other axioms follow from transitivity and directedness.

Finally, any inner model containing $M$ as a subclass and $X$
as an element contains every $B_\alpha$ and computes the same
$L(B_\alpha)$ by absoluteness of satisfaction for set structures.
Hence $U=M(X)$. The same inclusion argument applies in an outer
universe with the same ordinals. It uses the individual sets
$V_\alpha^M$ and requires no definition of $M$ in that universe.

\subsection*{The transfer theorem}

\begin{samepage}
\begin{main}\label{main:transfer}
Assume $\WOC$ in $V$. If $M$ is an inner model of $\ZFC$ and
$X=V_{\gamma+\omega_1+1}$ for any ordinal $\gamma\geq\omega_1$,
then
\[
                        M(X)\models\WOC+\SVC(X).
\]

In particular, given any set $a$, choose $\gamma\geq\omega_1$
large enough that $a\in X$. Put $H=\HOD^V$ and $N=H(X)$.
Then $N$ contains $a$ and all the reals of $V$, satisfies
$\WOC+\SVC(X)$, and is a symmetric extension of $H$ by a system
in $H$. A generic filter witnessing this presentation may be
taken in a set-forcing extension of $V$.
\end{main}
\end{samepage}

\begin{proof}
Put $N=M(X)$. By Proposition~\ref{prop:transfer}, to prove the
first assertion it suffices to verify $\SVC(X)$ in $N$. We follow
Blass in coding by finite sequences of parameters
\cite[proofs of Theorems~4.3 and 4.5]{Blass}. Compare also
Ryan-Smith \cite[published version, proof of Proposition~3.19,
footnote~5]{RS} for the reals. Here one member of $X$ and an ordinal
will suffice.

Let $a$ be a nonempty set in $N$. Fix $\alpha$ and a level of
$L(B)$ containing $a$ and all its members, where
$B=M_\alpha\cup\{X\}$. Fix a well-order of $M_\alpha$ in $M$.
Both $M_\alpha$ and this well-order belong to $N$. We use them
as set parameters in $N$ without requiring a definition of $M$ there.
With $B$ fixed, the levels of $L(B)$ are absolute between $N$ and $V$.

Work in $N$. Each member of $a$ has a finite tree of definitions
over $L_0(B)$. At a successor stage record the formula and the
level over which it is used, and attach trees for its finitely
many parameters. At a limit stage use an earlier level. Since
$M_\alpha$ and $X$ are transitive, the possible leaves are the
fixed sets $B$ and $X$, elements of $M_\alpha$, and elements of $X$.

The level ordinals are bounded by the level fixed above.
Replace each leaf from $M_\alpha$ by its position in the chosen
well-order. For the remaining variable leaves, record their
positions in a tuple $x_0,\ldots,x_{k-1}$ of members of $X$.
Record $k$ as well. The tree shape, labels and these indices
can be written as finite lists from a fixed well-ordered set,
ordered first by length and then lexicographically. Thus all
the data apart from the tuple can be coded by an ordinal
below a fixed ordinal $\eta$.

Code the tuple by
\[
                  \{\pair{j,t}:j<k,\ t\in x_j\}.
\]
This set belongs to $X$, since $\delta=\gamma+\omega_1$ is a
limit ordinal and each tagged element belongs to $V_\delta$.
A missing tag $j<k$ gives $x_j=\emptyset$, even at the end
of the tuple. Evaluate
the trees using satisfaction for set structures. For invalid
codes or values outside $a$ return a fixed member of $a$.
This gives a surjection from $\eta\times X$ onto $a$ in $N$.

Thus $N\models\SVC(X)$, proving the first assertion.
For the second, take $M=H$ and $\gamma$ as in the statement.
Transitivity gives $a\in H(X)$ and $\B\subseteq H(X)$.
The symmetric presentation follows from
Theorem~\ref{main:uniform} below, applied at
$\eta=\gamma+\omega_1+1$ to $X=V_\eta$. Here the hypothesis
is $X\subseteq V_\eta$, which permits $X$ itself to have rank $\eta$.
\end{proof}

\subsection*{A third proof of Theorem~\texorpdfstring{\ref{main:unbounded}}{A}}
There is a short way of applying Proposition~\ref{prop:hit} in
the presence of small violations of choice. This gives the
following special case of Theorem~\ref{main:unbounded} without
using the covering lemma.

\begin{prop}\label{prop:svc}
Assume $\WOC$ and $\SVC(S)$ for some set $S$. Then there is a
well-orderable unbounded subset of $\B$.
\end{prop}

\begin{proof}
Applying $\SVC(S)$ to a singleton shows that $S\ne\emptyset$.
Let $U$ be the set of all one-to-one ordinal-indexed sequences
in $S\times\B$. Compare the use of such sequences in Duncan,
Goldberg and Karagila \cite[Lemma~2.4]{DGK}. The lengths are bounded by the Hartogs number of
$S\times\B$, so $U$ is a set. It contains the empty sequence.
Fix a surjection $F:\eta\times S\to U$ and put $p=\pair{S,F}$.

Order $\A_p(S)$ by least definition codes. By $\WOC$ choose a
member of each set in this family and list the chosen pairs by
first occurrences. This gives a sequence in $U$, say $F(\xi,x)$.
Each entry is definable from $p,x,\xi$ and its ordinal position
in the sequence.
Thus $\OD_{p,x}$ meets every member of $\A_p(S)$.
By Proposition~\ref{prop:hit}, $\B\cap\OD_{p,x}$ is unbounded.
It is well-orderable by least definition codes.
\end{proof}

No symmetric extension by set forcing of a model of $\ZFC$
can satisfy both $\WOC$ and $\omega\to(\omega)^\omega$.
This follows from Theorem~\ref{main:partition}. There is also
a proof avoiding the covering lemma. By Blass
\cite[Theorem~4.3]{Blass}, every such extension satisfies
$\SVC(S)$ for some $S$ (see also \cite[\S1]{RS}). Apply
Proposition~\ref{prop:svc} and the case $\lambda=\omega$ of
Lemma~\ref{lem:color}.

\begin{proof}[Third proof of Theorem~\ref{main:unbounded}]
We use only the first assertion of Theorem~\ref{main:transfer}.
Assume $\WOC$ in $V$. Take $X=V_{\omega_1+\omega_1+1}$ and
$N=M(X)$ with $M=\HOD^V$. By Theorem~\ref{main:transfer} and
Proposition~\ref{prop:svc}, $N$ has a well-orderable unbounded
family of functions from $\omega$ to $\omega$. Its well-order
remains a well-order in $V$, as witnessed by the isomorphism to
its order type in $N$. It remains unbounded since every possible
bound in $V$ already belongs to $N$.
\end{proof}

All three proofs use the covering construction of
Theorem~\ref{thm:cover}, the third through Lemma~\ref{lem:inner}.
The first and third use Lemma~\ref{lem:tail} and
Proposition~\ref{prop:hit}. None requires the symmetric
presentation of $N$.

\begin{samepage}
Alternatively, one can pass the partition relation itself to the
model $N$ of the third proof. If $\omega\to(\omega)^\omega$
held in $V$, it would hold in $N$. Indeed, $N$ and $V$ have
the same $[\omega]^\omega$, so each coloring in $N$ has the same
domain in $V$ and each homogeneous set in $V$ belongs to $N$
and is homogeneous there. But in $N$ we can apply
Proposition~\ref{prop:svc} and Lemma~\ref{lem:color} with
$b^\omega_i=i$ to obtain a coloring with no such set.\par
\end{samepage}

\section{A uniform symmetric presentation}\label{sec:uniform}

We work in $\ZF$ throughout this section. Put $H=\HOD^V$.
Karagila and Schilhan \cite[Theorem~12.2, pp.~37--38]{KaS} proved
that for every set $a$, the least inner model $H(a)$ containing $H$
as a subclass and $a$ as an element is a symmetric extension of $H$.
Our use of finitary permutations of $\omega$, finite supports and
names for rank truncations follows their proof. They note that
their results on quotients yield a fully generic filter for some
enumeration. Here one system and one invariant name serve for
all nonempty transitive $X\subseteq V_\eta$. From each
generic enumeration of $X$ over $H(X)$ we construct a fully
generic filter over $H$ directly.

For a nonempty set $X$ let $P_X=\Fn(\omega,X,{<}\omega)$ be the
set of finite partial functions from $\omega$ to $X$, ordered by
extension, with stronger conditions smaller. If $G$ is generic
and $g=\bigcup G$, then $g$ maps $\omega$ onto $X$ by density
and $G$ consists of all finite restrictions of $g$. We use $g$
and $G$ interchangeably in specifying the extension.

A \emph{symmetric system} $\Sys=(Q,\G,\mathcal F)$ consists
of a forcing notion $Q$, a group $\G$ of automorphisms of $Q$
and a normal filter $\mathcal F$ of subgroups of $\G$
\cite[Definitions~2.1--2.2]{KaS}. Normality means that
$\mathcal F$ is closed under conjugation by members of $\G$.
An automorphism acts on names recursively. A name is \emph{invariant}
if every member of $\G$ fixes it, and \emph{symmetric} if its
stabilizer belongs to $\mathcal F$. We use literal equality of
names. A name is hereditarily symmetric if it and all its
iterated subnames are symmetric.

For $\Sys\in H$ and a $Q$-generic filter $I$ over $H$, write
$H[I]_{\Sys}$ for the class of values at $I$ of all hereditarily
symmetric names in $H$. By the symmetric model theorem
\cite[Theorem~2.7]{KaS}, this is a transitive model of $\ZF$
containing $H$. We say that $\Sys$ \emph{presents} a model $N$
over $H$ if $N=H[I]_{\Sys}$ for some such $I$. The filter $I$
may lie in a further forcing extension of $V$.

\newpage
\begin{main}\label{main:uniform}
For every ordinal $\eta>0$ there are a symmetric system
$\Sys_\eta=(C^+,\G,\mathcal F)$ in $H$ and a single invariant
hereditarily symmetric name $\dot X$ in $H$ with the following
properties. In $H$, $C$ is countably generated as a complete
Boolean algebra, $C^+=C\setminus\{0\}$ and $\G$ is at most
countable.

For every nonempty transitive $X\subseteq V_\eta$, put $N=H(X)$.
For each $P_X$-generic $g$ over $N$ there is a $C^+$-generic
filter $I=I_X(g)$ over $H$ in $N[g]$ such that
\[
           H[I]=N[g],\qquad H[I]_{\Sys_\eta}=N,\qquad \dot X^I=X .
\]
In a single $P_{V_\eta}$-generic extension of $V$ there is
a family of such witnessing filters for all these ground sets
$X$ simultaneously. In particular, the same system presents
$H(a)$ for every $a\in V_\eta$.
\end{main}

The filter $I$ may vary with $X$ and $g$. Genericity over $N$
alone suffices for the individual assertion. Only the simultaneous
assertion calls for a generic over $V$.

All ground classes keep their original meanings. Assertions
about generics may be read by the forcing theorem. For each
$X$ the proof supplies a single $P_X$-name $\dot I_X\in N$ for
$I_X(g)$. We fix this name before testing either class equality.
We quantify in $V$ over the relevant ground names and ordinal
bounds, outside the forcing relation of $N$.

Write $\HS^H$ for the class of hereditarily symmetric names in
$H$ for the given system. At any fixed bound $\theta$ we may
use the checked sets $V_\theta^N$, $V_\theta^H$ and
$\HS^H\cap V_\theta^H$. The last two belong to $H\subseteq N$.
Genericity over $H$ is tested against the ground \emph{set}
of dense subsets of $C^+$ in $H$. We require no definition of
$H$ in $N$ or of a ground model in its extension.

\subsection*{Deciding a name from a support}

Let $\Pi$ be the group of permutations of $\omega$ moving only
finitely many points. It acts on $P_X$ by $(\pi p)(\pi i)=p(i)$.
A finite $s\subseteq\omega$ \emph{supports} a $P_X$-name $\rho$
if $\pi\rho=\rho$ whenever $\pi\in\Pi$ fixes $s$ pointwise.
We say that $\rho$ is hereditarily supported if $\rho$ and
each of its iterated subnames have finite supports.
We use name--condition pairs and write
\[
 \nr(\rho)=\sup\{\nr(\nu)+1:\pair{\nu,r}\in\rho\}
\]
for the name rank. The following lemma will allow us to identify
the entire value of a symmetric name by fixing finitely many
entries of the generic sequence.

\begin{lemma}\label{lem:support}
Let $X$ be nonempty, let $\rho$ be a hereditarily supported
$P_X$-name of name rank $\lambda$, and let $s$ support $\rho$.
If $p\in P_X$ and $s\subseteq\dom(p)$, there is a $z\in V_{\lambda+1}$
such that $p\Vdash_{P_X}\rho=\check z$.
\end{lemma}

\begin{proof}
Induct on $\lambda$. Write $A=V_\lambda$. We first show that
\[
                 \one_{P_X}\Vdash_{P_X}\rho\subseteq\check A .
\]
For $\pair{\nu,r}\in\rho$ and $q\leq r$, take a finite support
of $\nu$ and extend $q$ to $q'$ covering that support, using
any one member of $X$ to fill the missing positions. By induction
$q'$ forces $\nu=\check w$ for some
$w\in V_{\nr(\nu)+1}\subseteq A$. Such conditions are dense
below $r$, which proves the assertion by the atomic forcing
clauses. For $\lambda=0$ there are no pairs to check.

Put $p_0=p\res s$. For each $u\in A$, $p_0$ decides
$\check u\in\rho$. Otherwise, by density of deciding conditions,
there would be $q_0,q_1\leq p_0$ forcing opposite answers.
Interchange the points of $\dom(q_0)\setminus s$ with distinct
fresh integers outside both domains. This permutation fixes $s$
pointwise and makes the image of $q_0$ compatible with $q_1$.
Since it fixes both $\rho$ and $\check u$, this contradicts
the automorphism lemma.

By Separation let $z=\{u\in A:p_0\Vdash_{P_X}\check u\in\rho\}$.
Then $p_0$ forces $\check z\subseteq\rho$. Conversely, for each
$\pair{\nu,r}\in\rho$ we can strengthen any common extension
of $p_0$ and $r$ to force $\nu=\check w$ with $w\in A$, as above.
This extension also forces $\check w\in\rho$, so the decision
by $p_0$ gives $w\in z$. Thus $p_0$ forces equality, and so does $p$.
\end{proof}

\subsection*{Construction of the symmetric extension}

\begin{proof}[Proof of Theorem~\ref{main:uniform}]
Fix $\eta>0$. Let $\X$ be the set of all nonempty transitive
subsets of $V_\eta$. The set $\X$ is nonempty and ordinal definable, even
though its members need not be. This lets us code the Boolean
values of membership tests at all coordinates simultaneously.
In $V$ form the product of Boolean algebras
\[
                  D=\prod_{Y\in\X}\RO(P_Y)^V .
\]
The operations, including arbitrary joins, are specified uniquely
at each coordinate. Hence $D$ is complete in $\ZF$. We use the
product only for coding the tests.

For a downward closed $A\subseteq P_Y$ its regularization is
\[
       \reg_Y(A)=\{p\in P_Y:(\forall q\leq p)(\exists r\leq q)\
                                      r\in A\}.
\]
The regular opens are the fixed points of this operation.
Their joins are regularizations of unions and their meets are
intersections. The complement $\neg_Y A$ consists of the
conditions having no extension in $A$. The formulas for $\reg_Y$
and $\neg_Y$ make sense for arbitrary subsets of $P_Y$ and are
absolute on given sets between transitive models with the same
$P_Y$. They apply even when $Y$ is a singleton.

\step{Coding the algebra}
The algebra $D$ is ordinal definable from $\eta$, and its
ordinal definable elements form a Boolean subalgebra. Enumerate
them without repetitions as $\pair{U_b:b<\kappa}$, in order of
least definition codes as in Section~\ref{sec:tail}. Transfer the
order and finite Boolean operations to $\kappa$. Their graphs
are ordinal definable sets of tuples of ordinals. Hence the
coded Boolean algebra $B$ belongs to $H$. The enumeration itself
need not belong to $H$.

If $A\in\Pow(B)^H$, then $A$ is ordinal definable in $V$, so
the join of $\{U_b:b\in A\}$ in $D$ is ordinal definable as well.
Its index is the least upper bound of $A$ in $B$, a property
absolute to $H$ since it is bounded in $A$ and $B$. Thus $B$
is complete in $H$ and the coding preserves all joins taken
there.

\step{The generators}
For $i,j<\omega$ let $e_{ji}\in B$ be the index specified by
\[
 U_{e_{ji}}(Y)=
  \reg_Y\bigl(\{p\in P_Y:i,j\in\dom(p),\ p(j)\in p(i)\}\bigr)
                         \qquad(Y\in\X).
\]
The first index corresponds to the member. Uniform ordinal
definability puts the array of indices in $H$. In $H$ let $C$
be the least Boolean subalgebra of $B$ containing these indices
and closed under joins in $B$ of all its subsets in $H$.

Equality tests add no generators. If $d_{ij}$ is defined by
using $p(i)=p(j)$ instead, then
\[
                  d_{ij}=\bigwedge_{k<\omega}
                                (e_{ki}\leftrightarrow e_{kj}),
\]
where $\leftrightarrow$ denotes Boolean equivalence.
Indeed, at each coordinate $Y$ it is dense to specify both
entries. Equal entries give identical membership tests.
Below any decision of unequal entries, it is dense to put
an element of their symmetric difference at a fresh position
$k$. Such an element belongs to $Y$ by transitivity. This
proves the identity coordinatewise, and the meet is taken in $H$.

\step{The group and the filter}
Each $\pi\in\Pi$ is coded by its restriction to the finite set
of points it moves. This code is hereditarily finite. Extending
by the identity recovers $\pi$, so $\Pi$ is the same in $H$
and $V$ and is countable in $H$. Acting on each $P_Y$ as
above, $\pi$ acts on $D$ by taking images of the regular opens.
Each $\pi$ is ordinal definable, so this action permutes the
ordinal definable elements of $D$. The relation $U_c=\pi U_b$
is uniformly ordinal definable in $\pi,b,c$. Since $\Pi\subseteq H$
and $b,c$ are ordinals, the graph of the induced action on $B$
belongs to $H$. This action preserves all joins in $H$ and sends
$e_{ji}$ to $e_{\pi j,\pi i}$. Hence it maps $C$ onto itself.
Write $a_\pi$ for its restriction to $C$, identifying each
automorphism of $C$ with its restriction to $C^+$.

In $H$ take $\G=\{a_\pi:\pi\in\Pi\}$ and, for finite
$s\subseteq\omega$, put
\[
          \G_s=\{a_\pi:\pi\in\Pi,\ \pi\res s=\mathrm{id}_s\}.
\]
Since $\G_{s\cup t}\subseteq\G_s\cap\G_t$ and
$a_\pi\G_s a_\pi^{-1}=\G_{\pi[s]}$, these groups generate a
normal filter $\mathcal F$ of subgroups of $\G$. This argument
allows a kernel in the action. For $\eta=1$ the group $\G$ is
trivial. For $\eta\geq 2$ the coordinate $Y=V_2$ distinguishes
the tests $d_{ij}$ for distinct two-element sets $\{i,j\}$,
so the action is faithful. We have constructed $\Sys_\eta=(C^+,\G,\mathcal F)$ with the
stated size bounds.

\step{Recovering a coordinate in the smaller model}
Fix $X\in\X$ and put $N=H(X)$. In $V$ define
\[
                     j_X(b)=U_b(X)\qquad(b\in C).
\]
This is a unital Boolean homomorphism respecting all joins
of families in $H$. It satisfies $j_X(a_\pi b)=\pi[j_X(b)]$.
We need neither injectivity nor surjectivity.

We claim that the entire map $j_X$ belongs to $N$. The point
is to recover it without the product $D$ or the enumeration
$b\mapsto U_b$. Record in $H$ the table
\[
       T=\{\pair{A,\bigvee_C A}:A\in\Pow(C)^H\}.
\]
In $H$ start with $C_0$ consisting of $0,1$ and the generators
$e_{ji}$. At a successor stage retain all previous elements
and add the complements of elements and the joins of subsets
of the preceding stage. Take unions at limit stages. All these
stages are subsets of $C$. If growth were strict up to the
Hartogs number of $\Pow(C)$ in $H$, the sequence of stages
would give an injection of that ordinal into $\Pow(C)$ there.
A stable stage is a complete subalgebra containing the generators,
so equals $C$. The sequence up to stabilization belongs to $H$.

Now work in $N$. The finite conditions in $P_X$ are the same
as in $V$. Recursively assign subsets of $P_X$ to the indices
in the recorded stages. At stage zero the candidates are
$\emptyset$ for $0$, $P_X$ for $1$, and the regularizations
of the indicated membership tests for the $e_{ji}$, using $Y=X$.
At a successor stage, if $F$ is the assignment on the preceding
stage, the candidates for each new $b$ are
\[
 \neg_X F(c)\quad\text{if }b=\neg c,\qquad
 \reg_X\left(\bigcup_{c\in A}F(c)\right)
           \quad\text{if }\pair{A,b}\in T,
\]
where $c$ in the first case and all members of $A$ in the
second case belong to the preceding stage. At every stage,
including stage zero, assign to each new index the union of
all its candidates. Retain earlier values and take unions of
the functions at limits. This defines the recursion without
having to choose a representation or first prove agreement.

Back in $V$, induction on the stages identifies every candidate
for $b$ with $U_b(X)$. At stage zero this is the definition of
the indices. At successors use pointwise operations in $D$,
preservation of the recorded joins and absoluteness of the two
operations on subsets of $P_X$. Thus the final function in $N$
is $j_X$. In $N$ this is a unital Boolean homomorphism from
$C$ into $\RO(P_X)^N$. It satisfies the action law and preserves
all the recorded joins. Indeed, for each $\pair{A,b}\in T$,
\[
                 j_X(b)=\reg_X\left(\bigcup_{c\in A}j_X(c)\right).
\]
All these assertions are absolute on the displayed set parameters.

\step{The induced generic}
Take $G$ generic over $N$ for $P_X$ and put $g=\bigcup G$.
In $N[g]$ let
\[
               I=I_X(g)=\{b\in C:j_X(b)\cap G\ne\emptyset\}.
\]
Since $j_X\in N$, the single $P_X$-name
\[
           \dot I_X=\{\pair{\check b,p}:b\in C^+,\ p\in j_X(b)\}
\]
belongs to $N$. For every such $G$ we have $\dot I_X^G=I_X(g)$,
since $b$ enters the value of the name exactly when $G$ meets
$j_X(b)$.

The regular opens of $N$ meeting $G$ form an ultrafilter on
$\RO(P_X)^N$, since each open together with its Boolean complement
has dense union. Thus $I$ is an ultrafilter on $C$. If $A\in H$
is dense in $C^+$, then $\bigvee_C A=1$. Hence the union of
$j_X[A]$ is dense in $P_X$ and belongs to $N$. Since $G$ meets
this union, $I$ meets $A$. This proves genericity over $H$.
As $I\in N[g]$ and $H\subseteq N$, evaluation of names gives
$H[I]\subseteq N[g]$.

By definition,
\[
                e_{ji}\in I\quad\Longleftrightarrow\quad
                                       g(j)\in g(i).
\]
Indeed, the original open is dense below each condition in
its regularization, and $G$ contains every finite restriction
of $g$. Also, for $A\in\Pow(C)^H$,
\[
              \bigvee_C A\in I\quad\Longleftrightarrow\quad
                                         A\cap I\ne\emptyset .
\]
For this, meet the dense set of conditions below some member
of $A$ or below the complement of the join. Dually, the meet
belongs to $I$ exactly when every member of $A$ does.

\step{One name for all the transitive sets}
In $H$ define, for $\beta,\alpha\leq\eta$ and $i,j<\omega$,
\begin{align*}
 r_{\beta j}
    &=\bigwedge_{k<\omega}\left(\neg e_{kj}\vee
                                 \bigvee_{\xi<\beta}r_{\xi k}\right),\\
 \tau_{\alpha i}
    &=\{\pair{\tau_{\beta j},r_{\beta j}\wedge e_{ji}}:
                                    \beta<\alpha,\ j<\omega\},
\end{align*}
omitting name--condition pairs with zero coefficient.
The recursions commute with reindexing. Thus
$a_\pi(r_{\beta j})=r_{\beta,\pi j}$ and
$a_\pi\tau_{\alpha i}=\tau_{\alpha,\pi i}$ literally.
The group $\G_{\{i\}}$ fixes $\tau_{\alpha i}$, so induction
gives hereditary symmetry.

By the meet and join laws, induction on $\beta$ gives
\[
             r_{\beta j}\in I\quad\Longleftrightarrow\quad
                              \rank(g(j))\leq\beta .
\]
Indeed, every member of $g(j)$ occurs as some $g(k)$ by
transitivity of $X$ and surjectivity of $g$. The test says
that each such member has rank at most some $\xi<\beta$, or
equivalently has rank below $\beta$. This also covers $\beta=0$,
when the test says that $g(j)=\emptyset$.

A second induction gives the exact value
\[
                     \tau_{\alpha i}^I=g(i)\cap V_\alpha .
\]
When $r_{\beta j}\wedge e_{ji}\in I$, the rank test gives
$g(j)\subseteq V_\beta$, so $\tau_{\beta j}^I=g(j)$.
Conversely, for $y\in g(i)\cap V_\alpha$, take $j$ with
$g(j)=y$ and use $\beta=\rank(y)<\alpha$.

In particular, $\tau_{\eta i}^I=g(i)$ for every $i$. The name
\[
                    \dot X=\{\pair{\tau_{\eta i},1}:i<\omega\}
\]
is invariant under $\G$, is hereditarily symmetric and has
value $X$. Its definition in $H$ uses only $\eta$, the coded
algebra and the array of membership tests, all fixed before $X$.

\step{The two models}
Put $S=H[I]_{\Sys_\eta}$. Since $H\subseteq S$ and $X\in S$,
minimality (Section~\ref{sec:transfer}) gives $N\subseteq S$.
The appendix proves this directly without the symmetric model
theorem. Evaluating the sequence of names
$\pair{\tau_{\eta i}:i<\omega}\in H$ in $H[I]$ gives $g$.
Thus $N\subseteq H[I]$ and $G\in H[I]$. Evaluating $P_X$-names
from $N$ gives $N[g]\subseteq H[I]$, proving the first equality.

It remains to show $S\subseteq N$. For a $C^+$-name $\sigma\in H$,
use $j_X$ in $N$ to form the $P_X$-name
\[
       \sigma_X=\{\pair{\tau_X,p}:\pair{\tau,b}\in\sigma,\
                                                    p\in j_X(b)\}
\]
by recursion on subnames. By the definition of $I$ and the
action law for $j_X$, induction gives
\[
               (\sigma_X)^G=\sigma^I,\qquad
               \pi(\sigma_X)=(a_\pi\sigma)_X .
\]
If $j_X(b)=\emptyset$, the pair contributes nothing to either side of the first identity.

Suppose now that $\sigma$ is hereditarily symmetric. Some
$\G_s$ fixes $\sigma$, so $s$ supports $\sigma_X$. The same
argument for every subname shows that $\sigma_X$ is hereditarily
supported in $N$. Apply Lemma~\ref{lem:support} in $N$ to
$\rho=\sigma_X$ and $p=g\res s\in G$. Since $p$ forces $\sigma_X$
to equal a checked set of $N$, we have $\sigma^I\in N$.
This proves $S=N$.

\step{Simultaneous witnesses}
Take $f:\omega\to V_\eta$ generic over $V$ for $P_{V_\eta}$.
Each $X\in\X$ contains $\emptyset$ by Foundation and transitivity.
Let $r_X:V_\eta\to X$ fix $X$ pointwise and send everything
else to $\emptyset$. Put $g_X=r_X\circ f$.

The map $p\mapsto r_X\circ p$ projects $P_{V_\eta}$ onto $P_X$.
Indeed, if $q$ extends $r_X\circ p$, keep the old entries of
$p$ and copy $q$ on the new coordinates. This lifts $q$ to an
extension of $p$. Thus the inverse image of every dense subset
of $P_X$ is dense in $P_{V_\eta}$. The finite restrictions of $f$
map onto the finite restrictions of $g_X$, so $g_X$ is
$P_X$-generic over $V$ and therefore over $H(X)$, since both
models have the same finite conditions.

The maps $j_X$ form a set-indexed family in $V$ by their
definition from the common product. For each $X\in\X$ the
$P_{V_\eta}$-name
\[
 \dot J_X=\{\pair{\check b,p}:b\in C^+,\ p\in P_{V_\eta},\
                                     r_X\circ p\in j_X(b)\}
\]
has value $I_X(g_X)$. By Replacement in $V$ these names form
a family indexed by $\X$, giving a single name for the family
$\pair{I_X(g_X):X\in\X}$. Thus in $V[f]$ all three equalities
hold simultaneously for these $X$ and $g_X$.

For $a\in V_\eta$ put $X=\tc(\{a\})$. This is a nonempty
transitive subset of $V_\eta$. An inner model contains $a$
if and only if it contains $X$, so $H(a)=H(X)$.
\end{proof}

\subsection*{The witnessing filters}

For the application to Theorem~\ref{main:transfer}, take
$X=V_\eta$ with $\eta=\gamma+\omega_1+1$. Here $r_X$ is the
identity, so the single generic $f$ over $V$ gives the required
filter in $V[f]$. The transfer of $\WOC$ used the special form
of $X$. Theorem~\ref{main:uniform} by itself makes no assertion
about $\WOC$ in arbitrary models $H(a)$.

The qualification concerning the filter is essential. If
$a=\dot a^G$ for a name $\dot a\in H$ and a filter $G\in V$,
then $a$ is well-orderable in $V$. Indeed, well-order the
name--condition pairs of $\dot a$ in $H$. In $V$ retain the pairs
whose conditions belong to $G$ and order the values of the
subnames by first occurrences. This works even for a merely
symmetrically generic filter \cite[Definition~2.8]{KaS}.
Requiring such a filter in $V$ for every $a$ would imply the
axiom of choice.

If a single nonempty transitive ordinal definable $X$ is given
in advance, one can take $\eta=\rank(X)$ and use just the
coordinate $X$ throughout the construction. Indeed, the algebra
$D=\RO(P_X)^V$ is then ordinal definable, and $j_X$ is injective.
In either construction the diagram of $g$ determines $I$
uniquely. The generator values,
the values at $0,1$, the complement law and the equations for
the recorded joins determine membership in $I$ by induction
on the stages. This also gives a definition of $I$ in $N[g]$
from $g$ and parameters in $H$.

More generally, given $h:\omega\to X$, require of a solution
$J\subseteq C$ that $0\notin J$, $1\in J$, and that it satisfy
the membership and equality tests for $h$, the complement law
and all the recorded join equations. There is at most one such
$J$. Compute a candidate along the stages, accepting a new index
if some representation gives value $1$, and then check all the
equations. The recursion and the final bounded test are absolute
between transitive models of $\ZF$ containing $h$ and the fixed
parameters from $H$. Let $I(h)$ be the solution if one exists
and $\emptyset$ otherwise.
Since the full table $T$ is preserved by the action, solutions
correspond under reindexing. Thus
$I(h\circ\pi^{-1})=a_\pi[I(h)]$, including the case of failure.

\subsection*{Two observations about symmetry}
We also recover a description by hereditary definability.
In $H[I]=N[g]$ the sets hereditarily definable from ordinals
and individual parameters in $N$ are exactly the sets of $N$.
Indeed, $P_X$ is weakly homogeneous, since a finite permutation
can move one finite domain off another. If $b$ is such a
hereditarily definable set, assume by induction that its members
belong to $N$. Thus $b\subseteq V_\xi^N$ for some $\xi$.
Since the checked parameters are fixed, weak homogeneity implies
that the greatest condition forces the existence of a unique set
satisfying the given definition. For each $u\in V_\xi^N$ it also
decides whether $u$ belongs to that set. Separation in $N$
recovers $b$.
The converse follows from transitivity.

Literal stabilizers give the same extension as stabilizers
up to forced equality. Compare Grigorieff \cite[\S\S7.2 and 8.1]{Gr}.
In his convention the filter contains its normalizer, so we
can first restrict to that group. A subgroup belongs to the filter exactly when its
intersection with the normalizer does.

For a name $\tau$ hereditarily symmetric in the sense of
forced equality, recursively replace its immediate subnames
by equivalent names already treated. Take the union of the
translates of the resulting name under the subgroup
$\{\pi:\one\Vdash\pi\tau=\tau\}$. Each translate is forced
equal to $\tau$, so their union as sets of name--condition pairs
is forced equal to $\tau$ as well. This union is literally fixed
by that subgroup, and its subnames remain hereditarily symmetric
by normality. The converse is immediate.

\subsection*{Names for individual elements}

One name works for $X$. For $y\in N$ the name may depend on
the condition. For instance, if $y\in X$ we can set $g(i)=y$
at a fresh position and use $\tau_{\eta i}$. If $X$ is ordinal
definable and $y\in X$ is not, no $C^+$-name $\sigma\in H$
satisfies $\one_{P_X}\Vdash^N_{P_X}\sigma_X=\check y$.
Otherwise this test would define $y$ from ordinals in $V$,
since $N,j_X$ and $\sigma$ are ordinal definable.

Fix $\dot I_X$ as above. For $y\in N$ and a $P_X$-name $\tau\in N$,
put
\begin{align*}
 D_y&=\{q\in P_X:(\exists\sigma\in\HS^H)\
                          q\Vdash^N_{P_X}\sigma_X=\check y\},\\
 E_\tau&=\{q\in P_X:(\exists\, C^+\text{-name }\sigma\in H)\
                          q\Vdash^N_{P_X}\sigma_X=\tau\}.
\end{align*}
We read $N\subseteq S$ as density of every $D_y$, and
$N[g]\subseteq H[I]$ as density of every $E_\tau$.

Both sets belong to $N$. By Replacement in $V$, some $\theta$
strictly bounds the least ranks of witnesses for all $q\in D_y$.
Restricting $\sigma$ to $\HS^H\cap V_\theta^H\in H$ leaves $D_y$
unchanged and uses only set parameters and atomic forcing in $N$.
Likewise for $E_\tau$. For $y,\tau$ of bounded rank, a single
bound suffices for all such parameters and conditions, without
choosing witnesses.

By the appendix $D_\tau$ is dense. Here $y=\tau$,
the name itself. To show $D_\tau\subseteq E_\tau$, fix
$q\in D_\tau$ with $q\Vdash^N_{P_X}\nu_X=\check\tau$ for
$\nu\in\HS^H$.

In $H$, for finite $s\subseteq\omega$, let $\gamma_s$ list with coefficient $1$ the ordered-pair
names built from $\check i,\tau_{\eta i}$ for $i\in s$.
Then $\Gamma=\{\pair{\gamma_s,1}:s\in[\omega]^{<\omega}\}$
satisfies $\one_{P_X}\Vdash^N_{P_X}\Gamma_X=\dot G$.

In any $C^+$-extension $H[I^*]$ put $v=\nu^{I^*}$, $R=\Gamma^{I^*}$.
For transitive $U\ni v$ define $F$ on $U$ by
\[
 F(t)=\{F(u):u\in U,\ \exists r\in R\ (\pair{u,r}\in t)\}.
\]
This rank recursion works for arbitrary $v,R$. Since $H\models\ZFC$,
the maximum principle gives names in $H$ for $U,F$ and a name
$\sigma$ for $F(v)$. The defining conditions are bounded.
One reads values from pairs in $F$ by bounded quantifiers and
checks the two inclusions for each $t\in U$ by quantifying over
$F(t)$ and over $U,R$. Thus \eqref{eq:bounded} in the appendix
applies. Below $q$ the inputs are $\tau,G$, so induction on
subnames gives $q\Vdash^N_{P_X}\sigma_X=\tau$.

As above, translation gives $H[I]\subseteq N[g]$. For $S\subseteq N$,
Lemma~\ref{lem:support} gives more. If $\G_s$ fixes $\sigma\in\HS^H$,
every condition specifying the entries on $s$ decides $\sigma_X$
as a checked set of $N$.

\section*{Appendix. A direct verification of density}
We prove the density of $D_y$ for every $y\in N$, and hence
$N\subseteq H[I]_{\Sys_\eta}$, by constructing a single name
for each level of the hierarchy defining $N$.

Fix $\alpha$, put $B_\alpha=V_\alpha^H\cup\{X\}$ and let
$A_\xi=L_\xi(B_\alpha)$. For each $\xi$ we construct an invariant
hereditarily symmetric name $\rho_\xi\in H$, independent of $X$,
with
\[
             \one_{P_X}\Vdash^N_{P_X}(\rho_\xi)_X=\check A_\xi .
\]

\begin{samepage}
Here $\check A_\xi$ denotes the check name for the whole level.

For a bounded formula $\psi$ and $C^+$-names $\vec\tau$ in $H$,
the Boolean values satisfy
\begin{equation}\label{eq:bounded}
       j_X\big(\val{\psi(\vec\tau)}_C^H\big)
           =\val{\psi((\vec\tau)_X)}_{\RO(P_X)}^N .
\end{equation}
On the right each condition represents the regularization of
its cone. Replacing $b$ by all $p\in j_X(b)$ gives a family of
such values with join $j_X(b)$. Induction in the atomic clauses
for membership and equality therefore gives the formula, since
all joins and meets on the left are taken in $H$. Boolean
connectives are preserved by $j_X$. Bounded quantifiers use joins
and meets indexed by the pairs in the name for the bounding set.
This induction is uniform in the formula code.
\end{samepage}

The two inductions for $r_{\beta j}$ and $\tau_{\alpha i}$ apply
in the forcing language over $N$, since the conditions specifying
both entries decide the membership test and the enumeration
is forced to be onto. Thus $\one_{P_X}$ forces $(\dot X)_X=\check X$.
Write $Z=V_\alpha^H$ and let
$\dot B=\check Z\cup\{\pair{\dot X,1}\}$, using the $C^+$-check
name for $Z$. Set
\[
           \rho_0=\{\pair{\dot B,1}\}\cup\dot B\cup\dot X .
\]
This works since $\tc(\{B_\alpha\})=\{B_\alpha\}\cup B_\alpha\cup X$.
At limits take unions of the preceding names.

For the successor step write $\rho=\rho_\xi$. For each first-order
formula $\varphi(v,\vec w)$ and each finite tuple of pairs
$\pair{\nu_i,c_i}\in\rho$ of the required length, put
\[
 \delta=\{\pair{\tau,b\wedge
           \val{\varphi^\rho(\tau,\vec\nu)}_C^H}:\pair{\tau,b}\in\rho\},
\]
where quantifiers in $\varphi^\rho$ are restricted to $\rho$.
Enter $\delta$ in $\rho_{\xi+1}$ with coefficient $\bigwedge_i c_i$,
using $1$ for the empty meet and omitting zero coefficients
throughout. Each $\delta$ is supported by the union of the
parameter supports, and the group permutes the whole collection
of pairs. Thus the resulting name is invariant and hereditarily
symmetric.

Every $p\in j_X(\bigwedge_i c_i)$ forces the translated
parameters $(\nu_i)_X$ to belong to $\check A_\xi$. By
\eqref{eq:bounded} it forces $\delta_X$ to be
the subset defined over $\check A_\xi$ by $\varphi$ with those
parameters. Since satisfaction in this set structure is absolute,
$p$ forces $\delta_X\in\check A_{\xi+1}$, even if $p$ does not
decide the individual parameter values.

Conversely, fix a finite parameter tuple $\vec a$ from $A_\xi$.
Starting below any condition, apply the atomic membership clause successively to
$\check a_i\in(\rho_\xi)_X$. We obtain pairs
$\pair{\nu_i,c_i}\in\rho_\xi$ and a common strengthening in
all the $j_X(c_i)$ forcing $(\nu_i)_X=\check a_i$ for each $i$.
It activates the corresponding subset name, since $j_X$
preserves finite meets. Thus all the required subsets occur,
which proves the successor step.

Given $y\in N$, take $\alpha,\xi$ with $y\in A_\xi$.
Since $\one_{P_X}$ forces $\check y\in(\rho_\xi)_X$, the atomic
membership clause gives dense witnesses for $D_y$ among the
immediate subnames of $\rho_\xi$. Hence $D_y$ is dense.

\section*{Acknowledgments and contributions}

\begingroup
\linespread{0.92}\small
I initiated and guided this research in collaboration with
ChatGPT~6.3 Astra. Following my earlier paper~\cite{Spector},
I proposed revisiting the compatibility of $\WOC$ with
$\omega\to(\omega)^\omega$ and using Karagila and Schilhan's extension
of Vop\v enka's theorem to pass to a symmetric extension of $\HOD$.

ChatGPT developed the argument using ordinal definability and
Hjorth's theorem, the adaptation of Shelah's ranks, the combinatorial
proof, and the proofs of the covering, transfer and uniform
presentation results. It also helped draft the paper, search the
literature and check the proofs.

I used Claude Fable~5.2 and Gemini~4 Neon for independent checks
of the proofs, including the direct and uniform constructions of
symmetric extensions. I also used Grok Heavy and later Grok Build
to check the combinatorial proof. Fable observed that the enumeration
could be recovered from its diagram and later suggested using
the membership tests alone. Fable also drew my attention to
Lupini's solution of Shani's question.

Claude Opus~5.6 pointed out that in the first version I had cited
the wrong passage in Judah and Shelah's paper. It also suggested
explaining in Section~\ref{sec:uniform} how the uniform construction
builds on Karagila and Schilhan's proof. Moreover, Opus proposed
deriving a proper three-coloring of the shift graph
on $[\omega]^\omega$ from Theorem~\ref{main:unbounded}. Neon suggested
using Truss's model to show that three colors are best possible.
ChatGPT developed the countdown of Lemma~\ref{lem:color} and both
results on finite words, found the short proof of sharpness using
Di Prisco's result, and observed the application to Shani's model.
\par
\endgroup

\newpage
\begingroup
\renewcommand{\bibliofont}{\fontsize{9.3}{10.35}\selectfont}

\endgroup

\end{document}